\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\nn}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\w}[1]{\texttt{#1}}
\newcommand{\htmap}{\operatorname{ht}}
\newcommand{\mr}{\operatorname{mr}}
\newcommand{\rf}{\operatorname{rf}}
\newcommand{\Inn}{\operatorname{Inn}}
\newcommand{\coker}{\operatorname{coker}}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\begin{document}
\title[Fusion numbers, marked disk groups and cyclic covers]{Fusion numbers, marked disk groups and cyclic branched covers}
\author{Fereydoun Memarzanjany}
\date{January 3, 2027}
\begin{abstract}
The fibered knot numbered 889975 in Dunfield and Gong's nineteen-crossing table has ribbon fusion number two. All its smooth homotopy-ribbon disks in the standard four-ball induce the same knot-group kernel, with free-by-cyclic quotient of free rank four and meridional rank three. Their exteriors and their degree-$n$ cyclic branched covers ($n\ge 2$) are topologically $s$-cobordant relative to the boundary. The 83-crossing zero-surgery friend in record 60129 has fusion number three. Twisted cohomology forces at least four meridional generators for every smooth homotopy-ribbon exterior. For a separate marked one-relator group, impose $\mu^n=1$ on the meridian, where $n\ge 2$. The kernel of height modulo $n$ in this quotient is torsion-free, word-hyperbolic and rationally acyclic. It contains a free subgroup of rank two. For $n=2$ the kernel is integrally acyclic of rank two. Kernel rigidity for a band sum assumes a peripheral identification and genus-five fibering.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A smooth properly embedded disk $D\subset B^4$ with boundary a knot $K\subset S^3=\partial B^4$ is a \emph{ribbon disk} if the radial function $x\mapsto \|x\|^2$ on the standard four-ball restricts to a Morse function on $D$ having only index-zero minima and index-one saddles, with no index-two maxima. Because $\chi(D)=1$, a ribbon disk with $b$ saddles has $b+1$ minima. Following Dunfield and Gong~\cite[\S2.8]{DG25}, the \emph{ribbon fusion number} $\rf(K)$ of a ribbon knot $K$ is the least number of saddles among all smooth ribbon disks for $K$ in $B^4$.

Determining exact fusion numbers above one requires matching a certified multi-band ribbon movie against an obstruction valid across all competing ribbon disks. For our two examples, fibering and a dihedral representation respectively give lower bounds in the wider category of homotopy-ribbon disks, where one does not assume a handle decomposition without three-handles on the disk exterior.

\begin{definition}\label{def:conventions}
Let $K\subset S^3$ be an oriented knot with exterior $E_K=S^3\setminus\nu(K)$ and zero-framed Dehn surgery $Z_K=S^3_0(K)$.
\begin{enumerate}
\item A \emph{smooth homotopy-ribbon disk} for $K$ is a smooth properly embedded disk $D\subset B^4$ with $\partial D=K$ such that the inclusion $E_K\hookrightarrow X=B^4\setminus\nu(D)$ induces a surjection $\pi_1(E_K)\twoheadrightarrow\pi_1(X)$ (equivalently, $\pi_1(Z_K)\twoheadrightarrow\pi_1(X)$, since $\partial X\cong Z_K$ is obtained by attaching $D\times S^1$ to $E_K$ along the zero-framed longitude; compare Conway~\cite[\S1]{Conway24}). Every ribbon disk is homotopy-ribbon: reading the radial function inward from $S^3=\partial B^4$ to the origin builds $X$ from $E_K\times[0,\varepsilon]$ (rounding corners and taking the disk off the center if needed) by attaching $b$ two-handles at the saddles, $b+1$ three-handles at the minima and one four-handle at the center.
\item A \emph{marked group} is a pair $(G,\mu)$ consisting of a group $G$ and a distinguished element $\mu\in G$ normally generating $G$. Two marked groups $(G,\mu)$ and $(G',\mu')$ are isomorphic if an isomorphism $G\xrightarrow{\sim} G'$ carries $\mu$ to a conjugate of $\mu'$ (or of $(\mu')^{-1}$ when unoriented). The \emph{meridional rank} $\mr(G,\mu)$ is the minimum $k\ge 1$ such that $G$ is generated by $k$ elements each conjugate in $G$ to $\mu$ or $\mu^{-1}$.
\end{enumerate}
Because carving $b+1$ radial minima and $b$ radial saddles from $B^4$ gives an absolute handle decomposition of a ribbon disk exterior $X$ with one zero-handle, $b+1$ one-handles with generators represented by small meridians at the minima and $b$ two-handles~\cite[\S6.2]{GS99}, \cite[p.~3 and Figure~1]{HKP20}, any ribbon disk with $b$ saddles satisfies $\mr(\pi_1(X),\mu_K)\le b+1$.
\end{definition}

Throughout this paper we write free-group words in lowercase generators with capital letters for their inverses, write $t v t^{-1}=\Psi(v)$ in a semidirect product $F_r\rtimes_\Psi\langle t\rangle$ where a tuple $\Psi=(w_1,\dots,w_r)$ lists the generator images in alphabetical order, and orient knot diagrams by increasing edge labels with mark equal to an \emph{inverse-positive} meridian $x_i=(\mu_i^+)^{-1}$ (Section~\ref{sec:m-lower}). Row and slot indices in planar diagrams are zero-based.

We study three explicit planar inputs printed in full in Appendix~\ref{app:pd}:
\begin{itemize}
\item $W$ denotes the $19$-crossing diagram \w{19nh\_000889975} from Table~5 of Dunfield and Gong~\cite{DG25} and \w{plausibly\_unknown.csv} in version~1 of~\cite{DGdata}.
\item $M$ denotes the $83$-crossing zero-surgery \emph{friend} diagram in zero-based data record $60129$ after the header of \w{more\_zero\_friends.csv} in~\cite{DGdata}, whose listed $19$-crossing base knot is \w{19nh\_004017528}. Our theorems concern the $83$-crossing friend diagram $M$ itself; neither $W$ nor $M$ is \w{18nh\_00000601}.
\item $L$ denotes the $66$-crossing two-component link diagram in Appendix~\ref{app:pd}, and $K$ denotes the knot obtained from $L$ by the oriented smoothing of zero-based row $22=(87,64,88,65)$ joining $87$ to $65$ and $88$ to $64$ (the smoothing itself has $65$ crossings, or $66$ if we keep a temporary Type~I curl).
\end{itemize}

The finite diagram and word checks for our first two theorems use the printed tables. No external $3$-manifold or Floer homology software enters those proofs.

\begin{theorem}\label{thm:fusion}
In the standard four-ball $B^4$, the ribbon fusion numbers of $W$ and $M$ are $\rf(W)=2$ and $\rf(M)=3$. For every smooth homotopy-ribbon disk $D\subset B^4$ with $\partial D=M$, the exterior group $\pi_1(B^4\setminus\nu(D))$ satisfies $\mr(\pi_1(B^4\setminus\nu(D)),x_{74})\ge 4$, and the three-band ribbon disk of Section~\ref{sec:movies} attains meridional rank $4$.
\end{theorem}

\begin{theorem}\label{thm:w-rigid}
The knot $W$ is fibered of genus four. Every smooth homotopy-ribbon disk $D\subset B^4$ for $W$ induces the same kernel $\ker(\pi_1(E_W)\twoheadrightarrow\pi_1(B^4\setminus\nu(D)))$ on the knot group, and its marked exterior group is isomorphic to
\begin{equation}\label{eq:w-group}
\big(F(a,b,c,d)\rtimes_P\langle t\rangle,\,t\big),\qquad P=(b,\,c,\,d,\,\w{dCCbAbcdCCdd}),
\end{equation}
where $t$ corresponds to the inverse-positive meridian $x_1$ at port $8$. This marked group satisfies $\mr(F(a,b,c,d)\rtimes_P\langle t\rangle,t)=3$. Moreover, for any two smooth homotopy-ribbon disks $D_1,D_2\subset B^4$ for $W$, their exteriors $B^4\setminus\nu(D_1)$ and $B^4\setminus\nu(D_2)$ are aspherical and topologically $s$-cobordant relative to their common boundary $S^3_0(W)$, and for each integer $n\ge 2$ the $n$-fold cyclic branched covers $\Sigma_n(B^4,D_1)$ and $\Sigma_n(B^4,D_2)$ are topologically $s$-cobordant relative to $\Sigma_n(S^3,W)$.
\end{theorem}

For the third object, we separate the purely algebraic properties of the marked one-relator group from the geometric and software identifications linking it to the smoothed knot $K$.

\begin{theorem}\label{thm:group-covers}
Consider the marked one-relator group
\begin{equation}\label{eq:min-group}
G=\langle x,y\mid W_0\rangle,\qquad W_0=\w{xYXYxyXyyyXXXyx},\qquad \mu=\w{xyxYXY},
\end{equation}
equipped with the height homomorphism $\htmap\colon G\twoheadrightarrow\Z$ defined by $\htmap(x)=3$ and $\htmap(y)=2$, so that $\htmap(\mu)=1$. Under $t=xY$ and $z=yt^{-2}$, the group $G$ splits as $F(a,b,c,d,e)\rtimes_\Phi\langle t\rangle$ with $a_i=t^i z t^{-i}$ written $(a,b,c,d,e)$ for $0\le i\le 4$,
\begin{equation}\label{eq:min-semidirect}
\Phi=(b,\,c,\,d,\,e,\,\w{DCbeDAbe}),\qquad \mu=\w{bdEB}\,t.
\end{equation}
For each integer $n\ge 2$, set $Q_n=G/\nn{\mu^n}$ and $K_n=\ker(\htmap\bmod n\colon Q_n\twoheadrightarrow\Z/n\Z)$. Then:
\begin{enumerate}
\item Both $Q_n$ and $K_n$ are word-hyperbolic. The group $K_n$ is torsion-free and rationally acyclic ($\widetilde{H}_*(K_n;\Q)=0$), satisfies $H_k(K_n;\Z)=0$ for all $k\ge 2$, and admits a finite two-dimensional classifying space $Y_n$ with $\chi(Y_n)=1$.
\item For every $n\ge 2$, the elements $x^n,y^n\in K_n$ freely generate a free subgroup of rank two. More generally, for integers $p,q\ge 1$: in $G$, the pair $x^p,y^q$ freely generates $F_2$ if and only if $(p,q)\neq(1,1)$; in $Q_n$ for $n\ge 3$, it freely generates $F_2$ if and only if $p\nmid 3$ or $q\nmid 4$; and in $Q_2$, the same equivalence holds for every $(p,q)\neq(2,1)$.
\item At degree $n=2$, the group $K_2$ is integrally acyclic ($\widetilde{H}_*(K_2;\Z)=0$) and has minimum generator rank $2$. Consequently $\mr(G,\mu)\ge 3$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:knot-covers}
Let $K\subset S^3$ be the oriented smoothing of row $22$ of the diagram $L$ in Appendix~\ref{app:pd}.
\begin{enumerate}
\item Suppose the exterior of $L$, with its meridian and preferred longitude slopes, is orientation-preservingly homeomorphic to the exterior of the black sublink after $(+1,-1)$ Dehn surgery on the red unlink of Gompf, Scharlemann and Thompson~\cite[Proposition~10.1 and Figure~19, pp.~2341--2344]{GST10}, with the twists and cusp order in Section~\ref{subsec:k-geom} and with corresponding slopes preserved. Then $K$ bounds a smooth homotopy-ribbon disk $D_{\mathrm{GST}}\subset B^4$ whose exterior has marked fundamental group $(G,\mu)$ with $\mu$ the inverse-positive meridian of $K$.
\item Assume in addition that $K$ is fibered of genus five. Then every smooth homotopy-ribbon disk $D\subset B^4$ for $K$ induces the same kernel on $\pi_1(E_K)$ and has marked exterior group $(G,\mu)$; in particular, $K$ admits no zero-band or one-band ribbon disk in $B^4$. Any two smooth homotopy-ribbon disk exteriors for $K$ are topologically $s$-cobordant relative to $S^3_0(K)$, and for every $n\ge 2$ the $n$-fold cyclic branched cover $U_n=\Sigma_n(B^4,D)$ of the four-ball along $D$ is aspherical with $\pi_1(U_n)\cong K_n$, any two such covers are topologically $s$-cobordant relative to $\partial U_n=\Sigma_n(S^3,K)$, and $\ker(\pi_1(\partial U_n)\twoheadrightarrow K_n)$ has infinite-dimensional rational first homology.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:scope}
Dunfield and Gong discuss diagrammatic band searches and fusion bounds in~\cite[\S\S2.3, 2.7--2.8, 5.3]{DG25}; both $W$ and $M$ carried undecided slice and ribbon flags in version~1 of~\cite{DGdata}, from which we draw no priority inference. In a contributed preprint dated 29~December 2026, Tark~\cite[Part~2, Corollary on four explicit ribbon classifications from actual derivative caps]{Tark26} reported ribbonness of \w{19nh\_000889975} with fusion number at most $9$ via derivative-link compression ($10$ minima and $9$ saddles); we have not audited that construction, and our two-band movie and lower bound $\rf(W)\ge 2$ are independent of it.

Related classification results concern different equivalence relations.
Meier and Zupan~\cite[Theorems~1.3 and~1.5]{MZ25} classify fibered
homotopy-ribbon disks for generalized square knots up to isotopy.
Meier and Miller~\cite[\S4.5]{MM25} use kernels of inclusion maps
to distinguish disks even modulo local knotting. Agol and
Ren~\cite[Theorem~1.7 and \S2]{AR26} relate strong homotopy-ribbon
concordance in a homotopy $I\times S^3$ between fibered knots to
compression of monodromies, following Casson and Gordon.
Here we fix the boundary map's domain and impose surjectivity on
fundamental groups. We neither assume a disk fibration nor classify
compressions.

Theorems~\ref{thm:fusion}--\ref{thm:knot-covers} leave several questions open. We draw no conclusion about smooth or topological isotopy of the disks from the relative topological $s$-cobordism of their exteriors. We do not apply topological four-manifold surgery over free-by-cyclic groups without assuming goodness. No uniqueness of the marked disk group is asserted for $M$, and no conclusion is drawn for slice disks failing boundary $\pi_1$-surjectivity. For $K$, we do not decide whether a ribbon disk exists with two or more bands, and in Theorem~\ref{thm:group-covers}(2) the single pair $(p,q)=(2,1)$ in $Q_2$ is undecided by our finite tables. The Andrews--Curtis moves between $(W_0,\mu)$ and $(\mu,\w{xxxYYYY})$ are reversible. This calculation gives no construction of an embedded disk with boundary $K$. We give no conversion between ribbon movies and Andrews--Curtis trivializations. We claim no implication in either direction between ribbonness of $K$ and ordinary or stabilized triviality of the Akbulut--Kirby presentation $\mathrm{AK}(3)$. Finally, under the geometric hypotheses $K_n$ is the fundamental group of the cover of the \emph{four-ball along the disk}. Its boundary is the knot cover $\Sigma_n(S^3,K)$ of the knot (for instance $\det(K)=1$, so $H_1(\Sigma_2(S^3,K);\Z)=0$). Separate investigations of \w{18nh\_00000601}, three-strand braid lifts and sixfold knot-cover censuses are disjoint from the case proofs here.
\end{remark}

\section{Methodology}\label{sec:methodology}

\subsection*{Human and AI contributions}
This primarily AI-generated manuscript records a research program
directed by Fereydoun Memarzanjany. Project records give the following
account of AI contributions.
\begin{itemize}
\item OpenAI GPT-6.3 Astra supplied the meridian-square cocycle
argument and the dimensions $(4,4)$ for the friend $M$, both movies,
the $W$ page with its $108$ eliminations, marked group and character
calculations, a surgery transcription and the integer certificates.
Google Gemini~4 Neon worked on the earlier $W$ quotient, surgery link,
band sum and two-generator reduction for the double cover. The
finite-group comparison below draws on work by Neon and Astra.
Astra and Neon contributed the $W$ word proofs in Lean. Astra prepared
their port. The original implementer of the separate cocycle inequality
in Lean is unidentified.
\item Anthropic Claude Opus~5.5 checked markings, movies and the
$M$ dimensions and helped prepare software environments. Opus~5.6
examined the count in Tark's report without replaying its geometric
certificates. Claude Fable~5.2 reviewed a precursor of the height-kernel
argument for a different knot.
\item OpenAI Codex using GPT-6.3 Astra unified the meridian
conventions, supplied the $66$ labels, developed the Magnus exclusions
and a character argument, treated $M$ for homotopy-ribbon disks and ran
checks. Google Gemini~4 Carbon (high reasoning effort) prepared and
checked a unified draft. Separate Codex sessions (GPT-6.3 Astra,
maximum effort) revised and reviewed the preceding text. Later Codex
work recovered and tested the rank-five calculation, checked the
markings and extended the formal evidence. For this version Codex
(GPT-6.3 Astra) condensed the page data, wrote a common proof using
finite groups, checked computations and literature, and revised the
text and disclosures.
\end{itemize}
A separate Codex session (GPT-6.3 Astra, ultra effort) conducted an
independent AI reading of the expanded finite-group revision and
recommended the clarifications in the abstract and
Remark~\ref{rem:scope} incorporated here. Earlier AI reviews covered
only the preceding versions. These AI checks do not constitute human
mathematical verification.

\subsection*{Verification boundaries and data availability}
The proof data appear in Table~\ref{tab:fissions} and
Appendix~\ref{app:certs}. Section~\ref{sec:checks} distinguishes the
checks on these data from ancillary experiments. We specify the
algorithms here so the checks can be repeated from the paper. The
project scripts and logs are private. Numerical checks used Python
3.12.3 and SymPy 1.12. Earlier exploration also used C++, GAP and
solver code using NumPy and SciPy.

Section~\ref{subsec:k-geom} gives software evidence for the two hypotheses of Theorem~\ref{thm:knot-covers}. Theorems~\ref{thm:fusion}--\ref{thm:group-covers} do not require those inputs. Regina~7.4 (Python package 7.4.1)~\cite{Regina} provides an optional check of the movies. SnapPy~3.3.2 with Spherogram~2.4.1~\cite{SnapPy,Spherogram} supported the diagram and peripheral comparisons. The Lean results described in Section~\ref{sec:checks} concern abstract groups and linear algebra only. They do not verify the diagram identifications, four-dimensional topology or the cyclic-cover theorems.

\section{Planar rotation systems and ribbon movies}\label{sec:movies}

We encode a link projection on $S^2$ with $N$ crossings by $N$ zero-based four-tuples $(a,b,c,d)$ of edge labels. At row $i\in\{0,\dots,N-1\}$, the four ports $4i+j$ ($j\in\{0,1,2,3\}$) are ordered counterclockwise around the crossing from above, with the under-strand in slots~$0,2$ (oriented $a\to c$ on the input diagrams), and the over-strand occupying odd slots~$1$ ($b$) and~$3$ ($d$). Equal edge labels pair the $4N$ ports by a fixed-point-free involution $A$. Let $r(4i+j)=4i+((j+1)\bmod 4)$ rotate one slot counterclockwise around crossing~$i$, and write $\bar{p}=r^2(p)$ for the opposite port at the same crossing.

In this rotation system, the cycles of $A\circ r$ are the oriented face boundaries (turning counterclockwise at each crossing corner, hence clockwise around the interior of each face), while the cycles of $A\circ r^2$ are the oriented strand traversals, two opposite traversals for each link component containing at least one crossing. If the underlying $4$-valent graph has $c_{\mathrm{proj}}$ connected components, embedding each component separately on $S^2$ gives $V_m-E_m+F_m=2$ with $E_m=2V_m$, so planarity of every projection component is equivalent to $\#\mathrm{cycles}(A\circ r)-N=2c_{\mathrm{proj}}$ and an even number $2c_{\mathrm{link}}$ of $(A\circ r^2)$-cycles.

Table~\ref{tab:fissions} specifies two consecutive band fissions on $W$ and three consecutive band fissions on $M$, applied with no intervening Reidemeister moves.

\begin{table}[htbp]
\caption{Consecutive band-fission data on $W$ and $M$ (zero-based ports).}\label{tab:fissions}
\begin{tabular}{clcr}
\toprule
Diagram & Ordered port sequence $p_0,\dots,p_{l+1}$ & Over bits & Half-twists \\
\midrule
$W$ & $32,64,10,11,4,3,53,54$ & \w{100011} & $-2$ \\
    & $2,95,115,111$          & \w{00}     & $0$ \\
$M$ & $52,53$                 & (empty)    & $0$ \\
    & $156,166$               & (empty)    & $0$ \\
    & $109,41$                & (empty)    & $0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:upper}
The port operations in Table~\ref{tab:fissions} and the face-move sequences in Appendix~\ref{app:pd} realize smooth ribbon disks in $B^4$ with two saddles for $W$ and three saddles for $M$. In particular, $\rf(W)\le 2$ and $\rf(M)\le 3$.
\end{proposition}

\begin{proof}
At the start of each fission in Table~\ref{tab:fissions}, the $4$-valent projection graph is connected ($c_{\mathrm{proj}}=1$, with $19$ and $33$ crossings before the two fissions of $W$ and $83$ crossings before all three fissions of $M$), so every $(A\circ r)$-cycle bounds an open disk face on $S^2$. For the strip operations retain only the pairing and over/under data. Strand directions need not stay fixed. Let a fission record specify ports $p_0,\dots,p_{l+1}$ ($l\ge 0$), bit string $b_0\dots b_{l-1}\in\{0,1\}^l$, and signed half-twist integer $\tau\in\Z$. We verify that the $l+2$ edges $\{p_m,A(p_m)\}$ ($0\le m\le l+1$) are pairwise distinct and that for each $0\le m\le l$ the port $p_m$ and the port $A(p_{m+1})$ lie in the same face cycle $F_m$, with $F_0,\dots,F_l$ pairwise distinct. Consequently, simple arcs across the open disk faces $F_0,\dots,F_l$ join $\{p_0,A(p_0)\}$ to $\{p_{l+1},A(p_{l+1})\}$ along an embedded projected band core on $S^2$ meeting the diagram transversely once at each intermediate edge $\{p_{j+1},A(p_{j+1})\}$ ($0\le j<l$) and nowhere else.

Cut the $l+2$ selected edges. Orienting $\{p_0,A(p_0)\}$ horizontally with $p_0$ on the west and $A(p_0)$ on the east puts the corner from $p_0$ to $r(p_0)$ on the north side, so $F_0$ lies to the north and the strip departs northward with left and right rails carrying $(a_0,b_0)=(p_0,A(p_0))$. Let $s=4N$ be the next available port index before this fission.
\begin{enumerate}
\item \emph{Initial half-twists.} For $m=0,\dots,|\tau|-1$, allocate crossing $h/4$ starting at port $h=s+8l+4m$. Attach $(a_m,b_m)$ to $(u,v)$, where $(u,v)=(h+2,h+3)$ when $\tau<0$ (left rail under at $h+2\to h$, right rail over at $h+3\to h+1$) and $(u,v)=(h+3,h)$ when $\tau>0$ (left rail over at $h+3\to h+1$, right rail under at $h\to h+2$), continuing northward with $(a_{m+1},b_{m+1})=(\bar{v},\bar{u})$.
\item \emph{Intermediate crossings.} At edge $\{p_{j+1},A(p_{j+1})\}$ ($0\le j<l$), since $A(p_{j+1})\in F_j$ and $p_{j+1}\in F_{j+1}$, placing $F_j$ to the south and $F_{j+1}$ to the north places $p_{j+1}$ on the west (meeting the left rail first) and $A(p_{j+1})$ on the east (meeting the right rail second). Set $u=s+4j+2$ if $b_j=1$ and $u=s+4j+3$ if $b_j=0$, and set $v=u+4l$. Pair $p_{j+1}$ with $u$, $\bar{u}$ with $v$, and $\bar{v}$ with $A(p_{j+1})$, while attaching the incoming rails to $(r(u),r(v))$ and continuing with $(\overline{r(u)},\overline{r(v)})$. Because $u$ and $v$ are even when $b_j=1$ and odd when $b_j=0$, both rails pass over the intermediate edge when $b_j=1$ and under when $b_j=0$.
\item \emph{Terminal attachment.} Entering $F_l$ from the south with $A(p_{l+1})\in F_l$ places $p_{l+1}$ on the west and $A(p_{l+1})$ on the east, so attaching the final left and right rails to $p_{l+1}$ and $A(p_{l+1})$ closes the planar strip without self-crossing.
\end{enumerate}
In every stage we verify that the planar Euler condition holds and that the link component count increases by exactly~$1$ ($1\to 2\to 3$ on $W$ with $19\to 33\to 37$ crossings; $1\to 2\to 3\to 4$ on $M$ with $83$ crossings throughout). Because attaching a one-handle to $c$ circles increases the number of boundary circles to $c+1$ only for an orientable fission of one circle into two (a non-orientable attachment leaves $c$ unchanged and a merge gives $c-1$), every band is automatically orientable.

After the final fission, Appendix~\ref{app:pd} lists a sequence of elementary face moves by their sets of distinct crossing indices. A singleton $\{v\}$ names a monogon face $F=(p)$ with $A(r(p))=p$ (a Type~I curl), deleted by joining $A(\bar{p})$ to $A(\overline{r(p)})$. A pair $\{v_1,v_2\}$ names a bigon face $F=(p_1,p_2)$ on two distinct crossings with $\{p_1\bmod 2,\,p_2\bmod 2\}=\{0,1\}$; since the two bigon edges are $\{r(p_1),p_2\}$ and $\{r(p_2),p_1\}$ and $r(p_1)\equiv p_1+1\equiv p_2\pmod 2$, each strand keeps constant over/under parity across both crossings, certifying a valid Type~II cancellation. For either deletion follow opposite ports through the deleted crossings to reconnect surviving ports. This rule is independent of the choice of a valid bigon with the same index pair. Disconnected projection components split in $S^3$ by separating simple curves on $S^2$ thickened to spheres. Thus we may redraw the components in separate disks, use the faces of each component on its own sphere, and set aside each newly crossing-free circle as a split unknot. A triple $\{v_1,v_2,v_3\}$ names a triangle face $F=(p_1,p_2,p_3)$ on three distinct crossings with $\{p_1\bmod 2,\,p_2\bmod 2,\,p_3\bmod 2\}=\{0,1\}$. An alternating triangle would satisfy $r(p_m)\not\equiv p_{m+1}\pmod 2$ and hence $p_1\equiv p_2\equiv p_3\pmod 2$; mixed parities therefore guarantee a top, middle and bottom strand (a valid Type~III move), realized combinatorially by simultaneously swapping $u\leftrightarrow\bar{v}$ and $v\leftrightarrow\bar{u}$ across each of the three triangle sides $u=r(p_m),\,v=A(u)$ while preserving surviving crossing indices.

Direct execution in \w{movie.py} verifies $5$ Type~I, $16$ Type~II and $57$ Type~III moves ($78$ moves total) reducing $W$ to $0$ crossings and $3$ split circles, and $7$ Type~I, $38$ Type~II and $108$ Type~III moves ($153$ moves total) reducing $M$ to $0$ crossings and $4$ split circles. (Independently, Regina~7.4 (Python package 7.4.1)~\cite{Regina} matches successive diagrams by the indicated types of move, ending at unlink signatures \w{aaa} and \w{aaaa}.) Reading each movie backwards in $B^4$ from $b+1$ disjoint birth disks with a single radial minimum each and attaching the $b$ merging saddle bands produces a smooth connected orientable surface of Euler characteristic $(b+1)-b=1$ without radial maxima and with boundary $W$ ($b=2$) or $M$ ($b=3$).
\end{proof}

\section{The dihedral lower bound for \texorpdfstring{$M$}{M}}\label{sec:m-lower}

We first fix our Wirtinger and peripheral conventions for all diagrams. Orient each component by increasing edge labels; on a single-component $N$-crossing knot diagram, number the arc of an edge label $e$ by
\begin{equation}\label{eq:arc-index}
\mathrm{arc}(e)=\#\big\{(a,b,c,d)\in\mathrm{PD} : a<e\big\}\bmod N,
\end{equation}
so that row $(a,b,c,d)$ has incoming under-arc $i=\mathrm{arc}(a)$, outgoing under-arc $j=\mathrm{arc}(c)=(i+1)\bmod N$, over-arc $o=\mathrm{arc}(b)=\mathrm{arc}(d)$, and crossing sign $s=+1$ if $b-d\equiv 1\pmod{2N}$ (overpass slot $3\to 1$) and $s=-1$ if $d-b\equiv 1\pmod{2N}$ (overpass slot $1\to 3$). On a link, use the corresponding cyclic order within each component to determine the overpass direction. Place the basepoint $p_*$ above the projection plane, use chronological path concatenation, and let $x_m\in\pi_1(E_K,p_*)$ be the \emph{inverse} $(\mu_m^+)^{-1}$ of the right-handed positive meridian $\mu_m^+$ of arc~$m$. The path for $x_m$ descends to the left of the oriented arc, passes underneath to the right and returns to $p_*$.

Rotate a crossing so that the under-strand $i\to j$ points east; then for $s=+1$ the over-strand $o$ points south (and for $s=-1$ north). By the right-hand rule around a southward strand, descending on the west, passing underneath $o$ from west to east and returning on the east is the positive meridian $\mu_o^+=x_o^{-1}$; for either sign $s\in\{\pm 1\}$, the under-pass transport from $i$ to $j$ is $(\mu_o^+)^s=x_o^{-s}$. Pushing $x_j$ westward across the crossing therefore yields the Wirtinger relation
\begin{equation}\label{eq:wirtinger}
x_j = x_o^s x_i x_o^{-s}.
\end{equation}
Traversing the knot positively from a chosen starting arc $i_0$ accumulates the under-pass transports $\prod x_o^{-s}$, which has linking number $\sum s=\mathrm{wr}$ (the diagram writhe) with $K$ since $\operatorname{lk}(\mu_o^+,K)=+1$. Appending $(\mu_{i_0}^+)^{-\mathrm{wr}}=x_{i_0}^{\mathrm{wr}}$ gives the zero-framed longitude $\ell=(\prod x_o^{-s})\,x_{i_0}^{\sum s}$.

For the $83$-crossing diagram $M$ (which has writhe $-3$, and whose exterior matches the decorated $35$-tetrahedron triangulation in row~$60129$ of~\cite{DGdata} with peripheral matrix $-I$ in \w{geometry.py}, though our proof uses the diagram directly), any $(82\times 82)$ principal cofactor of the Fox matrix with rows $e_i+e_j-2e_o$ has absolute value $\det(M)=9$. Over $\F_3$, the unreduced system $c_i+c_j-2c_o\equiv 0\pmod 3$ has nullity~$2$, so up to $\operatorname{Aff}(\F_3)\cong S_3$ there is a unique nonconstant Fox $3$-coloring, defining a surjective homomorphism $\rho_0\colon\pi_1(E_M)\twoheadrightarrow S_3$ via $x_m\colon z\mapsto c_m-z\pmod 3$. Because $\ell$ bounds a Seifert surface in $E_M$ whose loops all have linking number zero with $M$, $\ell$ lies in the second derived subgroup $\pi_1(E_M)''$, while $S_3''=1$ (as also checked directly on the longitude word), so $\rho_0$ factors through $\pi_1(Z_M)$ where $Z_M=S^3_0(M)$.

\begin{lemma}\label{lem:m-extend}
For every smooth homotopy-ribbon disk $D\subset B^4$ with $\partial D=M$ and exterior $X=B^4\setminus\nu(D)$, the representation $\rho_0\colon\pi_1(Z_M)\twoheadrightarrow S_3$ extends across $\pi_1(Z_M)\twoheadrightarrow\pi_1(X)$ up to conjugation in $S_3$.
\end{lemma}

\begin{proof}
Let $B=\Sigma_2(B^4,D)$ be the double cover of $B^4$ branched along $D$, with boundary $\partial B=\Sigma_2(S^3,M)$ of first homology order $|H_1(\partial B;\Z)|=\det(M)=9$. In a $\Z/2\Z$-equivariant triangulation of $B$ with fixed subcomplex $D$ and deck involution $\tau$, the chain projection $C_*(B,D;\F_2)\twoheadrightarrow C_*(B^4,D;\F_2)$ has kernel $(1+\tau_*)C_*(B,D;\F_2)\cong C_*(B^4,D;\F_2)$. Since $D$ and $B^4$ are contractible, $H_*(B^4,D;\F_2)=0$, so $H_*(B,D;\F_2)=0$ and $\widetilde{H}_*(B;\F_2)=0$. Hence $\widetilde{H}_k(B;\Z)$ is finite of odd order for every $k\ge 1$.

Because $\pi_1(E_M)\twoheadrightarrow\pi_1(X)$ is surjective and induces an isomorphism $H_1(E_M;\Z)\xrightarrow{\sim} H_1(X;\Z)\cong\Z$, it restricts to a surjection on index-two height kernels, and filling the lifted meridian square $x_0^2$ along $D\times D^2$ gives a surjection $\pi_1(\partial B)\twoheadrightarrow\pi_1(B)$. Thus $H_1(\partial B;\Z)\twoheadrightarrow H_1(B;\Z)$ is onto and $H_1(B,\partial B;\Z)=0$. In the pair sequence $H_2(B;\Z)\to H_2(B,\partial B;\Z)\to H_1(\partial B;\Z)$ both outer groups are finite, so $H_2(B,\partial B;\Z)$ is finite; by Poincar\'e--Lefschetz duality and Universal Coefficients,
\begin{multline*}
H_2(B;\Z)\cong H^2(B,\partial B;\Z)\\
\cong \Hom(H_2(B,\partial B;\Z),\Z)\oplus\Ext^1_\Z(H_1(B,\partial B;\Z),\Z)=0.
\end{multline*}
The pair sequence therefore reduces to $0\to H_2(B,\partial B;\Z)\to H_1(\partial B;\Z)\to H_1(B;\Z)\to 0$. Since $H_2(B,\partial B;\Z)\cong H^2(B;\Z)\cong\Ext^1_\Z(H_1(B;\Z),\Z)$ has the same finite cardinality as $H_1(B;\Z)$, we obtain $|H_1(B;\Z)|^2=|H_1(\partial B;\Z)|=9$ and hence $H_1(B;\Z)\cong C_3$.

Killing the meridian square $x_0^2$ in $\pi_1(X)$ kills all conjugates of $x_0^2$ and yields a split extension $1\to\pi_1(B)\to\pi_1(X)/\nn{x_0^2}\to C_2\to 1$ split by the image of $x_0$. Dividing by the characteristic subgroup $[\pi_1(B),\pi_1(B)]$ produces a quotient $\pi_1(X)\twoheadrightarrow H_1(B;\Z)\rtimes C_2\cong C_3\rtimes C_2$. Because $(\pi_1(X)/\nn{x_0^2})_{\mathrm{ab}}\cong C_2$, the involution acts on $C_3$ by negation, yielding $\pi_1(X)\twoheadrightarrow D_6\cong S_3$. Precomposing with the surjection $\pi_1(E_M)\twoheadrightarrow\pi_1(X)$ gives a surjective dihedral coloring of $M$, which coincides with $\rho_0$ up to conjugation by uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fusion} for $M$]
Let $V=\{(v_0,v_1,v_2)\in\F_2^3 : v_0+v_1+v_2=0\}$ be the two-dimensional standard permutation module over $\F_2$ for $S_3$. In the basis $b_0=(1,0,1),\,b_1=(0,1,1)$, the restriction of the standard dot product on $\F_2^3$ satisfies $b_0\cdot b_0=b_1\cdot b_1=0$ and $b_0\cdot b_1=1$, so $V\cong V^\vee$ is self-dual, and $V^{S_3}=0$.

For any group $G$ acting on $V$ through a surjection $\rho\colon G\twoheadrightarrow S_3$, a crossed homomorphism $u\in Z^1(G;V)$ satisfies $u(gh)=u(g)+\rho(g)u(h)$ and, in characteristic two, $u(g^{-1})=\rho(g^{-1})u(g)$, so on a word in generators each positive letter contributes its preceding prefix permutation applied to the generator variable while each inverse letter contributes the prefix permutation \emph{through} that letter. Since $V^G=0$, $\dim_{\F_2} B^1(G;V)=\dim_{\F_2} V=2$. For our meridian $x_0$, the image is a transposition, so $\rho(x_0^2)=\mathrm{id}_V$, so every coboundary $g\mapsto (\rho(g)-I)v$ vanishes at $x_0^2$ and evaluation $[u]\mapsto u(x_0^2)$ is well defined on $H^1$. Pinning $c_0=0$ on $M$, direct Gaussian elimination over $\F_2$ in \w{knots.py} yields
\begin{equation}\label{eq:m-dims}
\begin{aligned}
\dim_{\F_2} H^1(E_M;V)&=5,\qquad \dim_{\F_2} H^1(Z_M;V)=4,\\
\dim_{\F_2}\big\{[u]\in H^1(Z_M;V)&:u(x_0^2)=0\big\}=4.
\end{aligned}
\end{equation}
(As a negative control of equal determinant~$9$, the stevedore knot $6_1$ has corresponding dimensions $(1,0,0)$.)

Now let $D\subset B^4$ be any smooth homotopy-ribbon disk for $M$ with exterior $X=B^4\setminus\nu(D)$, $\partial X=Z_M$, and extending representation $\rho\colon\pi_1(X)\twoheadrightarrow S_3$ from Lemma~\ref{lem:m-extend}. Put $h=\dim_{\F_2} H^1(X;V)$. Because $\pi_1(Z_M)\twoheadrightarrow\pi_1(X)$ is surjective, restriction $\mathrm{res}^1\colon H^1(X;V)\to H^1(Z_M;V)$ is injective. Since $H^0(Z_M;V)=V^{S_3}=0$, the pair exact sequence $0=H^0(Z_M;V)\to H^1(X,Z_M;V)\to H^1(X;V)\xrightarrow{\mathrm{res}^1} H^1(Z_M;V)$ forces $H^1(X,Z_M;V)=0$. By Poincar\'e--Lefschetz duality and Universal Coefficients over $\F_2$ with $V^\vee\cong V$, we have $\dim_{\F_2} H^3(X;V)=\dim_{\F_2} H_1(X,Z_M;V)=\dim_{\F_2} H^1(X,Z_M;V)=0$ and $H^4(X;V)\cong H_0(X,Z_M;V)^\vee=0$. Since $\chi(X)=\chi(B^4)-\chi(D\times D^2)+\chi(D\times S^1)=0$, we also have $\chi(X;V)=2\chi(X)=0$, whence $\dim_{\F_2} H^2(X;V)=h$ and $\dim_{\F_2} H^2(X,Z_M;V)=\dim_{\F_2} H_2(X;V)=\dim_{\F_2} H^2(X;V)=h$. Exactness of $H^1(X;V)\to H^1(Z_M;V)\to H^2(X,Z_M;V)$ and~\eqref{eq:m-dims} therefore give $4\le 2h$, so $h\ge 2$.

Suppose $\pi_1(X)$ is generated by $k$ signed meridional conjugates $m_q=g_q x_0^{\epsilon_q} g_q^{-1}$ ($\epsilon_q\in\{\pm 1\},\,1\le q\le k$). By~\eqref{eq:m-dims}, every class in $H^1(Z_M;V)$ vanishes on $x_0^2$, so every $u\in Z^1(\pi_1(X);V)$ satisfies $u(x_0^2)=0$ and $u(x_0^{-2})=\rho(x_0^{-2})u(x_0^2)=0$. Since $\rho(x_0^{\pm 2})=\mathrm{id}_V$, the cocycle rule gives
\[
u(m_q^2)=u(g_q)+\rho(g_q)u(x_0^{2\epsilon_q})+\rho(g_q)u(g_q^{-1})=u(1)+0=0.
\]
On the other hand, $0=u(m_q^2)=(I+\rho(m_q))u(m_q)$. Because $\rho(m_q)\in S_3$ is a transposition, its fixed subspace $\ker(I+\rho(m_q))\subset V$ has dimension~$1$. Generation by $m_1,\dots,m_k$ makes evaluation $u\mapsto (u(m_1),\dots,u(m_k))$ an injection
\[
Z^1(\pi_1(X);V)\hookrightarrow\bigoplus_{q=1}^k\ker(I+\rho(m_q)),
\]
so $\dim_{\F_2} Z^1(\pi_1(X);V)\le k$ and $h=\dim_{\F_2} Z^1(\pi_1(X);V)-2\le k-2$. All arc marks are conjugate. Combining $h\ge 2$ with $h+2\le k$ proves $\mr(\pi_1(X),x_{74})\ge 4$. By Definition~\ref{def:conventions}(2), every ribbon disk for $M$ has at least $4-1=3$ saddles, matching Proposition~\ref{prop:upper} and proving $\rf(M)=3$.

Finally, for the three-band movie of $M$ in Table~\ref{tab:fissions}, all three fissions have empty bit strings and zero twists, use six distinct edges of $M$ in three distinct faces of $M$, and attach to pairs of edges with opposite incoming flags along each face boundary (running antiparallel across each strip). Consequently all three bands can be placed simultaneously on the original diagram of $M$, and each band loop compares its two meridians with no intervening underpass. Attaching the inward relative two-handles, three-handles and four-handle of Definition~\ref{def:conventions}(1) to $E_M$ presents $\pi_1(X)$ directly from $\pi_1(E_M)$ by adjoining
\[
x_{59}=x_{26},\qquad x_7=x_{79},\qquad x_{43}=x_{53},
\]
with mark $x_{74}$ at port~$8$ (automatically killing $\ell$). On this presentation, \w{knots.py} verifies $h=\dim_{\F_2} H^1(X;V)=2$, and the four minima together with $k\ge 4$ establish $\mr(\pi_1(X),x_{74})=4$. These three relations compute the kernel for this particular disk. The lower bound used no such presentation of a competing exterior.
\end{proof}

\section{Diagram quotients for \texorpdfstring{$W$}{W} and the smoothed link \texorpdfstring{$K$}{K}}\label{sec:pages}

\subsection{A page fibration and marked quotient for \texorpdfstring{$W$}{W}}\label{subsec:w-page}

\begin{proposition}\label{prop:w-page}
With $t=x_1$ (at port~$8$) of height~$+1$ and the free-group data $H,J,Y,V,T$ of Appendix~\ref{app:words}, the assignment $x_i\mapsto Y_i t$ ($0\le i\le 18$) defines an isomorphism $\pi_1(E_W)\xrightarrow{\sim} F_8\rtimes_H\langle t\rangle$ sending the zero-framed longitude to
\begin{equation}\label{eq:w-long}
\ell=\w{hcHBAEfadgebGFDC},\qquad H(\ell)=\ell.
\end{equation}
In particular, $W$ is fibered of genus four, and $T\colon F_8\twoheadrightarrow F(a,b,c,d)$ satisfies $T(\ell)=1$, $\ker T=\nn{b,c,e,f}$ and $T\circ H=P\circ T$ for $P$ in~\eqref{eq:w-group}.
\end{proposition}

\begin{proof}
Direct free reduction in \w{quotient.py} verifies $H\circ J=J\circ H=\mathrm{id}_{F_8}$, $Y_1=1$, all $19$ Wirtinger equations~\eqref{eq:wirtinger} under $x_i\mapsto Y_i t$, writhe $\sum s=-1$ on $W$, and evaluation of the over-pass transport product starting at incoming arc~$1$ followed by $x_1^{-1}$ to~\eqref{eq:w-long}, with $H(\ell)=\ell$. Moreover, the eight words $Y_i$ for $i\in B=\{6,7,10,12,15,16,17,18\}$ satisfy inverse composition identities in both orders with $V$, so $\{Y_i : i\in B\}$ is a free basis of $F_8$ and $\phi\colon\pi_1(E_W)\to F_8\rtimes_H\langle t\rangle$ is surjective.

To prove injectivity, write the height kernel of the Wirtinger presentation of $\pi_1(E_W)$ in Reidemeister--Schreier generators $y_{i,k}=t^k x_i t^{-1-k}$ ($0\le i\le 18,\,k\in\Z$), where $y_{1,k}=1$. At each height $-3\le k<3$, the first $18$ crossings ordered by incoming arc $i$ yield the relations $y_{o,k}y_{i,k+1}y_{o,k+1}^{-1}y_{j,k}^{-1}=1$ when $s=+1$ and $y_{i,k}y_{o,k+1}y_{j,k+1}^{-1}y_{o,k}^{-1}=1$ when $s=-1$. Repeatedly cyclically reducing rows and eliminating a generator occurring once in a row---minimizing lexicographically the six-tuple $(-|k|,\,\ell_r m_g,\,\ell_r,\,k,\,i,\,r)$ of negative absolute height, row length $\ell_r$ times total multiplicity $m_g$, row length $\ell_r$, height $k$, arc index $i$ and row index $r$---performs $108$ eliminations that express all $18$ height-zero generators $y_{i,0}$ ($i\neq 1$) together with both unit shifts $y_{b,\pm 1}=t^{\pm 1}y_{b,0}t^{\mp 1}$ ($b\in B$) as words in $\{y_{b,0}:b\in B\}$. Consequently the subgroup $K_0=\langle y_{b,0}:b\in B\rangle$ is $t^{\pm 1}$-conjugation invariant and contains every $y_{i,0}$, hence equals the entire height kernel of $\pi_1(E_W)$. Because the canonical epimorphism $F_8\twoheadrightarrow K_0$ composed with $\phi|_{K_0}\colon K_0\to F_8$ sends the standard generators to the free basis $\{Y_b:b\in B\}$, $F_8\twoheadrightarrow K_0$ is injective and $\phi$ is an isomorphism.

The Fox cofactor gives $\det(W)=121$. The exterior is irreducible since any embedded sphere bounds a ball on the side missing the knot. The kernel $F_8$ is finitely generated and is not of order two. By Stallings's fibering theorem~\cite[Theorem~2, p.~95]{St62}, $E_W$ fibers over $S^1$ with compact connected surface page $\Sigma$; its boundary $\partial\Sigma$ is connected because $\htmap(\pi_1(\partial E_W))=\Z$, so $\pi_1(\Sigma)\cong F_8$ gives $2g(\Sigma)=8$ and $g(\Sigma)=4$. Finally, $T=(D,1,1,c,1,1,\w{cDCBaBccD},\w{Bc})$ kills $b,c,e,f$ and $\ell$, and maps $a,d,g,h$ onto a free basis of $F(a,b,c,d)$ since
\[
d=T(a)^{-1},\quad c=T(d),\quad b=(T(h)c^{-1})^{-1},\quad a=(\w{cDCB})^{-1}T(g)(\w{BccD})^{-1};
\]
hence $\ker T=\nn{b,c,e,f}$, and $T\circ H=P\circ T$ holds on all eight generators.
\end{proof}

\subsection{Surgery transcription and Floer inputs for \texorpdfstring{$K$}{K}}\label{subsec:k-geom}

In Figure~19 of Gompf, Scharlemann and Thompson~\cite[p.~2344]{GST10}, set the left, right, middle and bottom twist boxes to $1,-1,3,-3$ full turns respectively. Reading west to east with $(\sigma_1\cdots\sigma_{m-1})^m$ for a positive full twist on $m$ strands (and reversed crossing signs for negative twists), the $32$-row surgery diagram \w{GST} in Appendix~\ref{app:pd} lists the eight crossings outside the boxes followed by the four boxes in order: the small black oval passes over the upper red strands on its left and under on its right, and the inner red verticals pass over the upper legs and under the lower legs of the red returns. Ordering the four components as (large black, outer red, inner red, small black) gives traversal lengths $(20,28,12,4)$. Deleting the black strands leaves the two red circles of the surgery picture, an unlink (also checked by simplifying this subdiagram). They are equipped with surgery framings $+1,-1$, and each has linking vector $(-3,-1)$ against the two black components, so the $(+1,-1)$ red Dehn surgeries preserve the zero framings and zero linking number of the black sublink.

By the handle slides of~\cite[Proposition~10.1 and its application, pp.~2341--2345]{GST10} after introducing a cancelling $1$-/$2$-handle Hopf pair the case $n=3,k=1$ is equivalent to $n=0,k=1$, which slides to the zero-framed unlink. Transport the unlink cap through these slides and the cancelling pair. Hence zero surgery on the black two-component link produces $\#^2(S^1\times S^2)$ and caps with two three-handles and a four-handle to the standard $S^4$; shrinking the initial zero-handle by an ambient isotopy to a coordinate ball, deleting its interior and taking the cores of the original two-handles in the remaining standard ball exhibits two disjoint smooth slice disks $D_1\sqcup D_2\subset B^4$ whose exterior $B^4\setminus\nu(D_1\sqcup D_2)\cong\natural^2(S^1\times B^3)$ is a four-dimensional one-handlebody. Indeed drilling out those cores removes the dual two-handles in the reversed decomposition, leaving its zero- and one-handles. (As noted in~\cite{GST10}, the explicit handle-slide standardization is essential here, because a free zero-surgery fundamental group alone does not certify standardness of the ambient four-ball.)

In \w{geometry.py}, SnapPy~3.3.2~\cite{SnapPy} fills the two red cusps of \w{GST} with slopes $(1,1)$ and $(-1,1)$ and exhibits a combinatorial simplicial isomorphism on $22$-tetrahedron canonical retriangulations to the exterior of the $66$-row two-component link $L$, with peripheral cusp matrices $(I,-I)$ extending across meridian fillings and preserving zero framings. Specifically, take the exteriors from \w{Link} in the indicated component order, use \w{dehn\_fill} on cusps $1,2$ and \w{filled\_triangulation}, then compare the two \w{canonical\_retriangulation} outputs with \w{isomorphisms\_to}. Check the identity cusp permutation and the two matrices above. This is a positive software witness, conditional on correct construction, filling, retriangulation and peripheral tracking. Reversing the two surgery signs gave no such match in this test. 

Under the stated peripheral hypothesis, smooth the map of compact
exteriors by close approximation in dimension three (see the account
of Munkres's result in~\cite[\S1, p.~1]{Mu14}). Closeness preserves
the boundary homology maps. Isotope the boundary maps in collars
to their linear representatives. Matching meridians gives a smooth
extension over the solid tori taking cores to cores, and the matching
preferred longitudes preserve the framings. The slopes are unoriented,
so simultaneous reversal of both signs on one cusp is allowed.
An orientation-preserving diffeomorphism of $S^3$ is isotopic to the
identity~\cite[p.~553]{Ha83}. Transfer the disks by a collar and orient
them to agree with $L$.

Smoothing row $22=(87,64,88,65)$ of $L$ by joining $87\leftrightarrow 65$ and $88\leftrightarrow 64$ (ports $91\leftrightarrow 88$ and their former partners, followed by removing the Type~I curl at port~$91$ to leave $65$ crossings) attaches an oriented band in a boundary collar of $B^4$, fusing $D_1\sqcup D_2$ into a smooth disk $D_{\mathrm{GST}}\subset B^4$ for $K$. Its exterior $X_{\mathrm{GST}}=B^4\setminus\nu(D_{\mathrm{GST}})$ has one zero-handle, two one-handles and one two-handle; turning these handles upside down attaches one relative two-handle, two relative three-handles and one relative four-handle to $Z_K\times[0,1]$, so $\pi_1(E_K)\twoheadrightarrow\pi_1(X_{\mathrm{GST}})$ is surjective and $D_{\mathrm{GST}}$ is homotopy-ribbon.

For the fibering hypothesis of Theorem~\ref{thm:knot-covers}(2), relabel the smoothed diagram consecutively along the orientation and call \w{pd\_to\_hfk} with \w{prime=2}. Evaluating $\widehat{HFK}$ over $\F_2$ on the $65$-crossing smoothed diagram with version~1.2.3 of \w{knot\_floer\_homology}~\cite{HFK} yields a bigraded table of total rank~$97$, top Alexander grading~$5$ of rank~$1$, and graded Euler characteristic vector
\[
(1,-4,7,-3,-8,15,-8,-3,7,-4,1).
\]
Assume these are the knot Floer ranks. The graded Euler characteristic equals the symmetrized Alexander polynomial~\cite[p.~313]{OS04}, so its breadth ten gives $g(K)\ge 5$. Indeed a genus-$g$ Seifert matrix has size $2g$. For every Alexander grading $i\ge 5$, universal coefficients bound the integral rank by the mod-two dimension, which is at most one. This applies in particular at $i=g(K)$. Juh\'asz's rank criterion~\cite[Theorem~1, $k=0$]{Ju08} now gives fibering. For a fibered knot the infinite cyclic cover retracts onto its fiber. The Alexander polynomial is therefore the characteristic polynomial of the action on the first homology of the fiber up to units, of breadth $2g(K)$, so $g(K)=5$. No absence of odd torsion is inferred. Theorem~\ref{thm:knot-covers} retains both geometric hypotheses.

\subsection{Direct free-word identification of the mark and semidirect structure}\label{subsec:k-mark}

\begin{proposition}\label{prop:k-free}
Under the surgery identification of Theorem~\ref{thm:knot-covers}(1), the exterior $X_{\mathrm{GST}}$ has marked fundamental group $(G,\mu)$ as in~\eqref{eq:min-group}, and $(G,\mu)$ admits the free-by-cyclic decomposition~\eqref{eq:min-semidirect}.
\end{proposition}

\begin{proof}
Index the $66$ arcs of $L$ by the row $0\le i\le 65$ at which each arc leaves an underpass (slot~$2$), and assign to arc~$i$ the word $U_i\in F(x,y)$ listed in Appendix~\ref{app:words}. Both components of $L$ have self-writhe~$0$ and inter-component linking number~$0$. Direct free reduction verifies all $66$ Wirtinger crossing equations~\eqref{eq:wirtinger} and shows that the under-pass transport products along both components reduce freely to~$1$. Repeatedly folding identically labeled directed edges out of identified vertices in the $66$-loop bouquet spelling $\{U_0,\dots,U_{65}\}$ collapses to the two-petal rose on $\{x,y\}$, proving that $\{U_i\}$ generates $F(x,y)$. The disk framings identify the boundary of the drilled one-handlebody with zero surgery. Its inclusion induces an isomorphism on fundamental groups because the dual relative handles have indices at least three. Because $S^3_{0,0}(L)=\partial(\natural^2(S^1\times B^3))$ has fundamental group isomorphic to $F_2$ and $F_2$ is Hopfian, this epimorphism $\pi_1(S^3_{0,0}(L))\twoheadrightarrow F(x,y)$ is an isomorphism identifying $\pi_1(B^4\setminus\nu(D_1\sqcup D_2))$ with $F(x,y)$.

At row~$22=(87,64,88,65)$ (which has crossing sign $s=-1$), the edges incident to ports~$91$ and~$88$ share a face. Its directed orbit in Section~\ref{sec:movies} is $(54,92,91,59)$, using $59=A(88)$. The arcs are $14$ and $17$, with labels
\[
U_{14}=\mu=\w{xyxYXY},\qquad U_{17}=g\,\w{xxxYYYY}\,g^{-1},\qquad g=\w{xyXY},
\]
and compatible orientations across the band. The saddle adds
a complementary two-handle. Its attaching circle in the old boundary
goes around one foot and inversely around the other, returning along
the opposite side of the strip (compare the local rule
in~\cite[\S2, Figure~1]{HKP20}). Approach both feet from above through
the sector between ports $91$ and $88$. The connecting arc meets no
strand, so the two basings agree there. The attaching word is therefore
$U_{14}U_{17}^{-1}$ up to conjugation and inversion. It cyclically
reduces to $W_0$ in~\eqref{eq:min-group}. This uses only the local
saddle description, with no ribbon assumption on the two disks.

For each retained row take the meridian just beyond its underpass,
away from the band and curl, using the same upper access path in the
collar. Its image remains exactly $U_i$ with the original row index.
Since $U_{22}=U_{14}^{-1}U_{17}U_{14}=\mu$ in $G$, the remaining
$65$ labels still generate $G$.

The remainder of the calculation is independent of the geometric hypothesis and proves the splitting in Theorem~\ref{thm:group-covers}. Set $t=xY$ and $z=yt^{-2}=\w{yyXyX}$ in $F(x,y)$, with inverse substitution $x=tzt^2,\,y=zt^2$; here $\htmap(t)=1$ and $\htmap(z)=0$. Write $a,b,c,d,e,f$ for $t^i z t^{-i}$ ($i=0,1,2,3,4,5$). Substituting into $W_0$, cyclically reducing and conjugating on the left by $t^4$ yields $\w{EBcdfEBad}=1$, while $\mu=(tztt)(ztt)(tztt)(t^{-2}Z)(t^{-2}Zt^{-1})(t^{-2}Z)=\w{bdEB}\,t$. Since both extreme shifts $a$ and $f$ appear once in $\w{EBcdfEBad}$, solving $f=\w{DCbeDAbe}$ (or $t^{-1}at=\w{adECBadC}$ after shifting down by~$1$) eliminates all translates outside $\{a,b,c,d,e\}$ outwards in both directions, identifying $G$ with $F(a,b,c,d,e)\rtimes_\Phi\langle t\rangle$ as in~\eqref{eq:min-semidirect}, where conjugation by the mark $\mu$ acts on $F_5$ by $B=\Inn(\w{bdEB})\circ\Phi$.
The mark normally generates $G$. Killing $\mu$ gives $xyx=yxy$ and $x^3=y^4$ by the displayed relator. The common power commutes with both generators. Since $xy$ conjugates $x$ to $y$, we have $y^3=x^3=y^4$, forcing $y=x=1$.
\end{proof}

\subsection{Based page coordinates for the comparison}\label{subsec:k-page}

For $K$ assume both hypotheses of Theorem~\ref{thm:knot-covers}(2).
We now compute the map of pages underlying the disk epimorphism.
Use the original indices on the remaining rows of $L$, even after
smoothing. This convention for $K$ differs from the sequential arc
numbering in~\eqref{eq:arc-index} used for $W$ and $M$.

Set $s_0=x_{14}$. Use $H,J,T$ and the eight initial values $Y_i$ of
Appendix~\ref{app:kpage}. In this paragraph the page alphabet has
ten letters. Substitution gives $HJ=JH=1$. To compute the other
$Y_i$, delete row $22$, replace edge labels $87,88$ by $65,64$
respectively, and follow each arc from slot~$2$ to the next slot~$0$,
continuing straight through every overpass. Entry into slot~$3$
at an overpass gives sign $+1$, entry into slot~$1$ gives $-1$.
For incoming, outgoing and over-arcs $i,j,o$ at a crossing, exchange
$i,j$ if the sign is negative. The equation for $x_i\mapsto Y_i s_0$
in $F_{10}\rtimes_H\langle s_0\rangle$ is then
\[
 Y_j H(Y_o)=Y_o H(Y_i).
\]
Whenever $Y_o$ is known, fill a missing under-arc from the other by
\[
 Y_j=Y_o H(Y_iY_o^{-1}),\qquad
 Y_i=J(Y_o^{-1}Y_j)Y_o .
\]
Scan in increasing original row order, using new words immediately
and freely reducing. The counts including the initial set are
$8,20,23,29,38,50,61,65$. Check the equation again on \emph{every}
row, including those that supplied no new word. The total reduced
length is $103629$.

These words generate $F_{10}$. Here and in the other folding checks
one can test generation as follows. Make a loop for each word with
all initial vertices identified and all internal vertices distinct.
Include the inverse of each directed edge with its inverse label.
At a vertex with two outgoing edges of the same label identify
their endpoints and merge the edges and their inverses. This keeps
the subgroup of reduced loop labels unchanged, since a jump between
identified endpoints lifts across the two edges with cancelling
labels. Iterate until no conflict remains. Here the initial $103566$
vertices become one, with one loop for each letter. As $Y_{14}=1$,
the height kernel thus maps onto $F_{10}$. By genus-five fibering
that kernel is itself free of rank ten. Hopficity gives an
isomorphism, and the section gives the asserted split coordinates.
Recall that a nonempty reduced word acts nontrivially on a finite
set by reading along a path with distinct vertices and completing
the resulting partial permutations. On homomorphisms to a fixed
finite group, precomposition by a surjective endomorphism of a
finitely generated group is injective and hence bijective. Thus all
finite quotients kill its kernel, proving Hopficity here.

Starting just after row $14$, take the transports in traversal order
and append $s_0$ for writhe $+1$. For a right-to-left evaluation,
prepending $x_o$ or $x_o^{-1}$ changes the page part $v$ respectively
to $Y_o H(v)$ or $J(Y_o^{-1}v)$. This gives the based word
\begin{equation}\label{eq:k-long}
 \ell=\w{FbaDhjIHCieGcAfBEgJd},\qquad H(\ell)=J(\ell)=\ell .
\end{equation}
In the five-letter target of~\eqref{eq:min-semidirect} put
$B=\Inn(\w{bdEB})\Phi$. Direct substitution and the same folding
test on the ten images of $T$ give
\[
 T(\ell)=1,\qquad TH=BT,\qquad T(F_{10})=F_5 .
\]
To check the marking, evaluate the $65$ retained $U_i$ in
$\Phi$ coordinates by substituting $x=bt^3$, $y=at^2$.
For every $i$ one gets $U_i=T(Y_i)\,\w{bdEB}\,t=T(Y_i)\mu$.
In particular $s_0$ goes to $\mu$. Using $\Phi$ in place of $B$
would break the one-step equation.

For either knot write $c:F_{2r}\twoheadrightarrow
\Gamma_\ell=F_{2r}/\nn{\ell}$ using~\eqref{eq:w-long}
or~\eqref{eq:k-long}. The normal closure is invariant in both
directions, so filling the longitude gives the split product with
height kernel $\Gamma_\ell$. Write $A_\ell c=cH$, $q_\ell c=T$.
Geometrically the filling caps the page. The induced identification
$i:\Gamma_\ell\to\Gamma$ with the closed fiber group satisfies
\[
 i A_\ell=A i,\qquad q i=q_\ell .
\]
Indeed the first identity uses conjugation by the same based
inverse-positive meridian ($x_1$ for $W$, $x_{14}$ for $K$).
The second uses the chosen projection of Proposition~\ref{prop:w-page}
for $W$ and the retained arc computation for $K$. Changing the
basing transports all maps together. Precomposing a competitor by
$i$ preserves equivariance and integral abelian agreement, and
reflects kernel equality.

\section{Marked-kernel rigidity, meridional rank, and relative \texorpdfstring{$s$}{s}-cobordisms}\label{sec:rigidity}

\subsection{Freeness of the height kernel and asphericity}\label{subsec:free-ker}

\begin{lemma}\label{lem:free}
Let $K_0\subset S^3$ be a fibered knot of genus~$r$ and let $X=B^4\setminus\nu(D)$ be the exterior of any smooth homotopy-ribbon disk $D\subset B^4$ for $K_0$. Then $X$ is aspherical, and the height kernel $J=\ker(\htmap\colon H\twoheadrightarrow\Z)$ of $H=\pi_1(X)$ is free of rank~$r$.
\end{lemma}

\begin{proof}
Boundary inclusion $Z=\partial X=S^3_0(K_0)\hookrightarrow X$ induces an isomorphism on $H_1(-;\Z)\cong\Z$, split by the image $s\in H$ of a meridian of height~$1$. Because $\ell=1$ in $\pi_1(Z)=\Gamma\rtimes\langle s_0\rangle$, where $\Gamma=\pi_1(\Sigma_r)$ is the closed genus-$r$ fiber surface group, $\pi_1(Z)\twoheadrightarrow H=J\rtimes\langle s\rangle$ maps $\Gamma$ onto $J$, so $J$ is finitely generated.

Set $R=\Z[H]$ and pass to the universal cover $\widetilde{X}$, whose pullback boundary $\widetilde{Z}$ is connected because $\pi_1(Z)\twoheadrightarrow H$ is surjective. Since $\widetilde{X}$ is simply connected, $H_0(\widetilde{X},\widetilde{Z})=H_1(\widetilde{X},\widetilde{Z})=0$. In the finite free right-$R$ cellular chain complex of $(\widetilde{X},\widetilde{Z})$, split off the surjection onto degree~$0$ and then the surjection onto its stably free degree-$1$ kernel, leaving a finite stably free complex in degrees~$2,3,4$. Dualizing by Poincar\'e--Lefschetz duality with the canonical group-ring involution $g\mapsto g^{-1}$ and adding finite free contractible pairs in degrees $(1,0)$ and $(2,1)$ produces a finite free right-$R$ chain complex
\begin{equation}\label{eq:chain-x}
0\longrightarrow R^b\xrightarrow{\;D_2\;} R^a\xrightarrow{\;D_1\;} R^e\longrightarrow 0,\qquad a=b+e,
\end{equation}
chain homotopy equivalent to $C_*(\widetilde{X})$, where $a=b+e$ follows from $\chi(X)=0$, $H_0\cong\Z$, and $\ker D_1=\operatorname{im} D_2$ since $H_1(\widetilde{X})=0$.

Let $\widehat{R}_+$ and $\widehat{R}_-$ be the two Novikov completions of $R$ consisting of formal series $\sum_{k\in\Z} s^k c_k$ ($c_k\in\Z[J]$) with $k$ bounded below or bounded above, respectively. Extending~\eqref{eq:chain-x} in degrees $\ge 3$ to a full free right-$R$ resolution of $\Z$ identifies the homology of~\eqref{eq:chain-x}$\otimes_R\widehat{R}_\pm$ in degrees~$0$ and~$1$ with $H_0(H;\widehat{R}_\pm)$ and $H_1(H;\widehat{R}_\pm)$, which we may compute from a presentation of $H$ on $s$ and a finite generating set $z_1,\dots,z_m$ of $J$ having all relations of $J$ together with both conjugation systems $s z_q s^{-1}=w_q^+(z)$ and $s^{-1}z_q s=w_q^-(z)$. Over both $\widehat{R}_+$ and $\widehat{R}_-$, $s-1$ is a two-sided unit (via $-\sum_{k\ge 0}s^k$ and $\sum_{k\ge 1}s^{-k}$), so the degree-$1$ Fox map $(u_s,u)\mapsto (s-1)u_s+\sum_{q=1}^m (z_q-1)u_q$ is onto and its kernel projects isomorphically to the $J$-coordinates $u\in\widehat{R}_\pm^m$. Right-module Fox differentiation of $s^{\pm 1}z_q s^{\mp 1}(w_q^\pm)^{-1}$ followed by right multiplication by the unit $w_q^\pm s^{\pm 1}$ yields $J$-blocks of the form $I_m-\widetilde{C}_\pm s^{\pm 1}$ with $\widetilde{C}_\pm\in M_m(\Z[J])$; the former inverts in $M_m(\widehat{R}_+)$ by $\sum_{k\ge 0}(\widetilde{C}_+ s)^k$ and the latter in $M_m(\widehat{R}_-)$ by $\sum_{k\ge 0}(\widetilde{C}_- s^{-1})^k$. Hence $H_0(H;\widehat{R}_\pm)=H_1(H;\widehat{R}_\pm)=0$.

Since $s-1$ kills the trivial module $H_0\cong\Z$, each column of $(s-1)I_e$ lies in $\operatorname{im} D_1$. Choose $L\in M_{a\times e}(R)$ with $D_1 L=(s-1)I_e$. Over either $\widehat{R}_\pm$, $s-1$ is invertible and $\operatorname{im} D_2=\ker D_1$, so the square matrix $[D_2\mid L]\in M_a(R)$ defines a surjection $\widehat{R}_\pm^a\twoheadrightarrow\widehat{R}_\pm^a$. Because $H$ is finitely generated and $\pm\htmap\colon H\to\Z$ is nonzero and discrete, Kochloukova~\cite[Theorem~1, p.~932]{Ko06} proves that all matrix rings over $\widehat{R}_+$ and $\widehat{R}_-$ are directly finite; therefore $[D_2\mid L]$ has a right inverse by freeness, hence is invertible over both $\widehat{R}_+$ and $\widehat{R}_-$. In particular, $D_2\colon R^b\to R^a$ is already injective over $R\subset\widehat{R}_+$, so $\widetilde{X}$ is simply connected and acyclic, hence contractible, proving that $X$ is aspherical.

Moreover, the top $b\times a$ blocks $U_\pm\in M_{b\times a}(\widehat{R}_\pm)$ of $[D_2\mid L]^{-1}$ satisfy $U_\pm D_2=I_b$. Let $\Pi_{\le 0}\colon\widehat{R}_+\to R$ and $\Pi_{>0}\colon\widehat{R}_-\to R$ retain the terms $s^k c_k$ ($c_k\in\Z[J]$) with $k\le 0$ and $k>0$ respectively; both projections have finite support and are right $\Z[J]$-linear, with $\Pi_{\le 0}+\Pi_{>0}=\mathrm{id}_R$ on $R$. Defining $\Psi\colon R^a\to R^b$ by $\Psi(v)=\Pi_{\le 0}(U_+ v)+\Pi_{>0}(U_- v)$ gives a right $\Z[J]$-linear retraction $\Psi\circ D_2=\mathrm{id}_{R^b}$. Restricting the exact sequence $0\to R^b\xrightarrow{D_2} R^a\xrightarrow{D_1} R^e\to\Z\to 0$ of free right $\Z[J]$-modules therefore splits $R^a/\operatorname{im} D_2\cong\operatorname{im} D_1$ as a projective right $\Z[J]$-module $\ker\Psi$, furnishing a projective resolution $0\to\ker\Psi\to R^e\to\Z\to 0$ of length at most~$1$. By the Stallings--Swan theorem~\cite{St68,Sw69}, $J$ is free of some finite rank~$r'$.

Consequently the infinite cyclic cover of $X$ has the homotopy type of $\bigvee^{r'} S^1$, so over the principal ideal domain $\Lambda=\Q[s^{\pm 1}]$ we have $H_2(X;\Lambda)=0$, $\dim_\Q H_1(X;\Lambda)=r'$, and $H_1(X,Z;\Lambda)=0$ (since $\Gamma\twoheadrightarrow J$ is onto). By Poincar\'e--Lefschetz duality and Universal Coefficients over $\Lambda$, $H_2(X,Z;\Lambda)\cong\overline{\Ext^1_\Lambda(H_1(X;\Lambda),\Lambda)}$ has rational dimension~$r'$ equal to that of the finite-dimensional torsion module $H_1(X;\Lambda)$. Exactness of $0\to H_2(X,Z;\Lambda)\to H_1(Z;\Lambda)\to H_1(X;\Lambda)\to 0$ with $\dim_\Q H_1(Z;\Lambda)=\dim_\Q H_1(\Sigma_r;\Q)=2r$ yields $2r=2r'$, so $r'=r$.
\end{proof}

\begin{remark}\label{rem:miller}
For a hypothetical one-band ribbon disk with fibered boundary, the two minima allow one to apply Miller~\cite[Corollary~1.13, p.~1484]{Mi21} to obtain a fibration of the ribbon exterior by genus-$r$ handlebodies. Lemma~\ref{lem:free} establishes $J\cong F_r$ and asphericity for arbitrary smooth homotopy-ribbon disks without handle restrictions. For ordinary ribbon disks the asphericity conclusion also
follows from the statement of Bartholdi, Ionin, Kuzminskiy and
Mikhailov~\cite[Corollary~B and the discussion on p.~1]{BIKM26}
applied to the two-complex for the exterior inside a contractible
two-complex. Our argument does not invoke that preprint or require
such a two-dimensional spine.
\end{remark}

\subsection{Excluding the reciprocal Alexander factor}\label{subsec:reciprocal}

Let $K_0\in\{W,K\}$ (under the hypotheses of Theorem~\ref{thm:knot-covers} when $K_0=K$), with genus $r=4$ for $W$ and $r=5$ for $K$, closed fiber group $\Gamma=\pi_1(\Sigma_r)$, and monodromy action $A\in\operatorname{Aut}(\Gamma)$ of the inverse-positive meridian. Our reference free quotients $q\colon\Gamma\twoheadrightarrow F_r$ (namely $T$ with target action $B=P$ for $W$, and the quotient of Sections~\ref{subsec:k-mark}--\ref{subsec:k-page} with target action $B=\Inn(\w{bdEB})\circ\Phi$ for $K$) satisfy $q\circ A=B\circ q$. The characteristic polynomials $f(u)=\det(uI-B_{\mathrm{ab}})$ are
\begin{equation}\label{eq:f-polys}
f_W(u)=u^4-4u^3+3u^2-2u+1,\qquad f_K(u)=u^5-2u^4+2u^3+u^2-2u+1.
\end{equation}
Write $f^*(u)=u^r f(u^{-1})$. In both cases $q^*H^1(F_r;\Q)$ is an invariant isotropic $r$-plane in $H^1(\Gamma;\Q)$, by surjectivity and $H^2(F_r;\Q)=0$. The quotient is its dual with inverse action by surface duality, since $A$ preserves orientation. As $f(0)=1$, $\det(uI-A_{\mathrm{ab}})=f(u)f^*(u)$. Modulo~$3$, both $f_W$ and $f_K$ are irreducible and distinct from $f_W^*$ and $f_K^*$, so any competing $A$-equivariant epimorphism $\pi\colon\Gamma\twoheadrightarrow F_r$ (with $\pi\circ A=S\circ\pi$) has target polynomial $\det(uI-S_{\mathrm{ab}})\in\{f,f^*\}$.

\begin{lemma}\label{lem:reciprocal}
For both $W$ and $K$, no height-preserving epimorphism from the knot group onto $F_r\rtimes_S\Z$ satisfies $\det(uI-S_{\mathrm{ab}})=f^*(u)$. Consequently for every competing equivariant epimorphism as above, $\det(uI-S_{\mathrm{ab}})=f(u)$, $\ker\pi_{\mathrm{ab}}=\ker q_{\mathrm{ab}}$, and after composing $\pi$ with an automorphism of $F_r$ we may assume $\pi_{\mathrm{ab}}=q_{\mathrm{ab}}$ and $S_{\mathrm{ab}}=B_{\mathrm{ab}}$.
\end{lemma}

\begin{proof}
Suppose $\det(uI-S_{\mathrm{ab}})=f^*(u)$, and work over a field $E$ splitting $f^*$ with simple roots (characteristic~$317$ for $W$ and~$19$ for $K$). Choose the time section to be the image of $x_0$ before choosing coordinates. This changes the action by an inner factor only. Denote this action again by $S$. Apply the Magnus homomorphism from $F_r$ into the units of the truncated Magnus algebra $E\langle\!\langle X_1,\dots,X_r\rangle\!\rangle/\mathfrak{m}^{l+1}$ ($l=3$ for $W$, $l=2$ for $K$) via $g_q\mapsto 1+X_q$ and geometric-series inversion. Injectivity after truncation is neither true nor needed. Substitution of the images of $S(g_q)-1$ for $X_q$ gives an algebra automorphism, with inverse induced by $S^{-1}$. Because the eigenvalues of $S_{\mathrm{ab}}$ are distinct in $E$, choose linear eigen-coordinates $Y_1,\dots,Y_r\in\mathfrak{m}$ so that the induced algebra automorphism $\widetilde{S}$ satisfies $\widetilde{S}(Y_q)\equiv\alpha_q Y_q\pmod{\mathfrak{m}^2}$ with $f^*(\alpha_q)=0$.

Replacing a coordinate $Y_q$ of eigenvalue $\alpha_q$ by $Y_q+c\,Y_{q_1}\cdots Y_{q_d}$ ($d\ge 2$) shifts the $Y_{q_1}\cdots Y_{q_d}$ coefficient of $\widetilde{S}(Y_q)$ by $c(\alpha_{q_1}\cdots\alpha_{q_d}-\alpha_q)$ without altering degrees $<d$. For $W$ over $E=\F_{317}$, the roots of $f_W$ are $(56,74,237,271)$ and those of $f_W^*$ are $(17,30,210,62)$; no product of two roots of $f_W^*$ (with repetitions allowed) is a root of $f_W$ or $f_W^*$, and for $I_W=(17,30,210)$ the triple product $17\cdot 30\cdot 210\equiv 271\pmod{317}$ is a root of $f_W$ outside the roots of $f_W^*$. Thus all $16$ quadratic monomials and the $I_W$ cubic monomial can be eliminated from every $\widetilde{S}(Y_q)$ ($1\le q\le 4$). For $K$, let $a\in\F_{19^3}$ satisfy the irreducible cubic $a^3+a^2+5a-1=0$ dividing $f_K^*\bmod 19$; since $\gcd(f_K,f_K')=1$ in $\F_{19}[u]$, $f_K^*$ has five simple roots over $E=\F_{19^6}$, and for $I_K=(a,a^{19})$ the product $a^{20}$ is a root of $f_K$ that is not a root of $f_K^*$, allowing elimination of the $I_K$ quadratic term from every $\widetilde{S}(Y_q)$ ($1\le q\le 5$). In both cases, for every nonempty contiguous subword $J$ of the selected tuple $I$, the $J$-coefficient of $\widetilde{S}(m)$ equals $a_J=\prod_{\alpha\in J}\alpha$ times the $J$-coefficient of $m$.

Write the image of Wirtinger generator $x_m$ as $m_m s_0$, where $s_0$ is the image of $x_0$ (so $m_0=1$). After interchanging $i$ and $j$ at crossings with $s=-1$, relation~\eqref{eq:wirtinger} becomes $m_j S(m_o)=m_o S(m_i)$. Writing $z_m^J\in E$ for the coefficient of a nonempty contiguous subword $J$ of $I$ in $m_m$, expanding $m_j\widetilde{S}(m_o)=m_o\widetilde{S}(m_i)$ gives
\begin{equation}\label{eq:cross}
z_j^J - a_J z_i^J + (a_J-1)z_o^J = \sum_{J=UV} a_V\big(z_o^U z_i^V - z_j^U z_o^V\big),\qquad z_0^J=0,
\end{equation}
summed over splittings into nonempty prefixes $U$ and suffixes $V$. Every single-letter column $z^{(\alpha)}$ ($\alpha\in I$) is nonzero because the $S$-translates of $\{m_m\}$ generate $F_r$ and a vanishing eigen-coordinate on all $m_m$ would vanish on $F_r$.
\begin{itemize}
\item On $W$ ($19$ arcs over $\F_{317}$), each single-letter linear system has pinned nullity~$1$ (rank~$18$). Normalizing each of the three linear columns independently only rescales the quadratic and cubic right-hand sides by nonzero scalars; both length-two systems $(17,30)$ and $(30,210)$ have full column rank~$19$ (unique solutions), and at $I_W=(17,30,210)$ ($a_{I_W}=271$) the coefficient matrix has rank~$18$ whereas the augmented matrix has rank~$19$ (\w{knots.py}), a contradiction. (As a positive control, $(56,74,237)$ on the realized branch gives consistent ranks $18$ and $18$.)
\item On $K$, pair $91$ to $88$ and their old partners to one another. Renumber along the joined oriented component from the edge entering port $0$. Using this $66$-row diagram before curl removal, the linear system at $\alpha=a$ has $\F_{19}$-rank $195=3\cdot 66-3$, so pinned nullity~$1$ over $\F_{19}(a)$ (and hence over $E$). Because the Wirtinger coefficients lie in $\F_{19}$, if $u\in\F_{19}(a)^{66}$ spans the pinned nullspace for $a$, its Frobenius conjugate $u^{(19)}$ spans the pinned nullspace for $a^{19}$; independent $E^\times$-rescalings of the two columns rescale the forcing vector at $I_K=(a,a^{19})$ by a single scalar in $E^\times$. Over $\F_{19}$, the quadratic matrix at $a^{20}$ has rank~$195$ and augmented rank~$196$, which remains inconsistent over $E$.
\end{itemize}
Thus $\det(uI-S_{\mathrm{ab}})=f(u)$. Since $\gcd(f,f^*)=1$ over $\Q$ and $F_r^{\mathrm{ab}}\cong\Z^r$ is torsion-free, $\ker\pi_{\mathrm{ab}}=\Gamma_{\mathrm{ab}}\cap\ker_\Q(f^*(A_{\mathrm{ab}}))=\ker q_{\mathrm{ab}}$, so $\pi_{\mathrm{ab}}$ and $q_{\mathrm{ab}}$ differ by a matrix in $\operatorname{GL}_r(\Z)$, which lifts to an automorphism of $F_r$. Indeed the two abelian quotient maps identify the same
lattice quotient with $\Z^r$, and swaps, inversions and elementary
additions lift by Nielsen moves. Conjugate the action along this
change of basis. Equivariance and surjectivity then force equality
of the abelian actions. The temporary $x_0$ section in the crossing
test changed no abelian action. In the kernel comparison we use the
original marked section throughout.
\end{proof}

\subsection{From abelian agreement to equality of kernels}\label{subsec:kernels}

\begin{proposition}\label{prop:unique-kernel}
Let $K_0\in\{W,K\}$ (under the hypotheses of Theorem~\ref{thm:knot-covers} for $K$), and let $\pi\colon\Gamma\twoheadrightarrow F_r$ be any epimorphism satisfying $\pi\circ A=S\circ\pi$ with $S$ an endomorphism, $\pi_{\mathrm{ab}}=q_{\mathrm{ab}}$ and $S_{\mathrm{ab}}=B_{\mathrm{ab}}$ as maps on integral abelianizations. Then $\ker\pi=\ker q$.
\end{proposition}

\begin{proof}
Write $F=F_r$ and use the based presentations of
Section~\ref{subsec:k-page}. Since $S\pi=\pi A$ is onto, $S$ is
onto and hence an automorphism. Our aim is to show that
$C=q(\ker\pi)$ is trivial. We first separate two parts of a return
operator on derivations. This separation persists with coefficients
in group algebras of arbitrarily large finite $p$-groups. It will let
us detect individual letters of a putative kernel word.

\smallskip\noindent\emph{Scalar calculation.}
For the row of Table~\ref{tab:spectra} in question, put $d=q_0-1$
and let $\zeta$ be a primitive $q_0$-th root. Use the character
$\chi$ taking the indicated powers of $\zeta$ on $F$. We have
$\chi B=\chi S=\chi^b$, where $b$ has order $d$ modulo $q_0$.
Thus one step cycles the nontrivial powers of $\chi$ and $d$ steps
return each of them to itself. Put $\xi=\chi q=\chi\pi$.

\begin{table}[htbp]
\caption{Prime-order character orbits and auxiliary moduli for $W$ and $K$.}\label{tab:spectra}
{\small
\begin{tabular}{cccccc}
\toprule
Case & $(q_0,b)$ & Exponents on $F_r$ & $g(u)$ & $p$ & $m$ \\
\midrule
$W$ & $(5,3)$  & $(1,3,4,2)$   & $u^3-4u^2+3u-1$              & $317$ & $316$ \\
$K$ & $(11,7)$ & $(4,6,9,8,1)$ & $u^4-25u^3+111u^2-22u+1$     & $13$  & $1098$ \\
\bottomrule
\end{tabular}}
\end{table}

For a character $\eta$ a derivation satisfies
$D(uv)=D(u)+\eta(u)D(v)$. On a free group the generator values form
an arbitrary column. To compute the pullback matrix $J_\eta(R)$
for a substitution $R$, give each image word a row. A positive
letter contributes the character of the prefix before it to its
column. A negative letter contributes minus the character of the
prefix through it. Thus the rows of $J_\chi(T)$ give the pullback
$Q$ and the exponents of $\xi c$ are respectively
\[
 (3,0,0,4,0,0,4,1),\qquad (1,9,6,10,0,0,8,10,5,8).
\]
Let $V,U$ be the returns on free target and open page derivations.
For $(R,\eta)=(B,\chi)$ or $(H,\xi c)$ start with the identity
matrix and for $j=0,\ldots,d-1$ multiply on the \emph{left} by
$J_{\eta^{b^j}}(R)$. For the longitude write $D_\ell$ for its
single prefix row at $\xi c$. With $h(u)=g(0)^{-1}u^{r-1}g(1/u)$,
the results are
\begin{equation}\label{eq:returns}
\begin{aligned}
 D_\ell Q&=0,\qquad D_\ell U=D_\ell,\qquad UQ=QV,\\
 \det(uI-V)&=(u-1)g(u),\\
 \det(uI-U)&=(u-1)^2g(u)h(u).
\end{aligned}
\end{equation}
Here are arithmetic details for reproducing the calculation. Store
a ring element as $q_0$ coefficients, convolve cyclically for products
and subtract the last coefficient from every entry after multiplication
or addition. For either matrix $M$, compute $c_0=1$ and
$k c_k=-\sum_{i=1}^k c_{k-i}\operatorname{tr}(M^i)$ through its size
for the descending characteristic coefficients over characteristic
zero. The second entry of $D_\ell$ for $W$ is $\zeta^3-1$, the first
for $K$ is $\zeta^9-\zeta^{10}$. Both stay nonzero at a primitive
root in characteristic $p$ from the table.

Since $\xi c(\ell)=1$, a derivation descends precisely when its
longitude value vanishes. Indeed vanishing then extends to every
conjugate and product of conjugates of $\ell^{\pm1}$. Thus the closed
derivations are $\ker D_\ell$. Their quotient in the open space is
one fixed line by~\eqref{eq:returns}, so the closed return polynomial
is $(u-1)gh$ both in characteristic zero and after reduction at $p$.

Over $\Q(\zeta)$ write the return polynomial for $S$ as $(u-1)g_S$,
removing the fixed line of principal derivations
$v\mapsto a(1-\chi(v))$. The free matrices have cyclotomic integer
entries. Division by the monic linear factor preserves integrality.
One-step pullbacks are isomorphisms conjugating successive returns.
They run through all Galois conjugates, so $g_S\in\Z[u]$. Inflation
along $\pi$ is injective by surjectivity and intertwines returns.
Hence $g_S$ divides $gh$. The cubics are irreducible over $\Q$ by
the rational root test. Neither quartic has a monic linear or quadratic
divisor modulo $13$ (try the $13+13^2$ possibilities). In each row
$g\ne h\bmod q_0$. At $\zeta=1$ in characteristic $q_0$ both free
returns reduce to the transpose of $B_{\rm ab}^d$, by integral abelian
agreement. Cancelling $u-1$ gives $g_S\equiv g\bmod q_0$, hence
$g_S=g$ by degree and irreducibility. This exact free polynomial
identity also reduces at $p$.

\smallskip\noindent\emph{A common finite quotient.}
Let $r_0:F\twoheadrightarrow P_0$ be \emph{any} finite $p$-group
quotient killing $C$. The subgroup $C$ is normal, $B C=C$ by
equivariance and invertibility, and $C\subseteq [F,F]$ by abelian
agreement. Intersect all $B$-translates of $\ker r_0$. Only finitely
many occur since $F$ is finitely generated and $P_0$ finite.
The resulting quotient $v:F\twoheadrightarrow P$ is again a finite
$p$-group by its diagonal embedding, still kills $C$ and carries an
automorphism $\beta$ induced by $B$. Since $vq$ kills $\ker\pi$,
there is an epimorphism $v':F\to P$ with
\[
 vq=v'\pi,\qquad vB=\beta v,\qquad v'S=\beta v'.
\]
The last identity follows by precomposition with $\pi$.

Set $k=\F_p(\zeta)$ with $\zeta$ now of order $q_0$, and let $I$
be the augmentation ideal of $k[P]$. It is nilpotent. Indeed if
$P\ne1$, choose a central element $z$ of order $p$ by the class
equation. Modulo $(z-1)$ one gets $k[P/\langle z\rangle]$, so by
induction $I^a\subseteq (z-1)$ for some $a$ and $I^{pa}=0$.
Direct powering of the exponent-sum matrix gives
$B_{\rm ab}^{dm}=1\bmod p$. The additive images $[v(x)]-1$ in
$I/I^2$ span it and factor through the abelianization modulo $p$.
Thus $\beta^{dm}$ acts trivially there, hence on all $I^j/I^{j+1}$
by multiplication, including the trivial augmentation quotient.
On $k[P]$ this makes $\beta^{dm}$ unipotent. A sufficiently large
$p$-power kills the unipotent part by the binomial formula, hence
fixes all group basis elements. We may therefore take
$n=dm p^a$ with $\beta^n=1$, allowing $a\ge0$ to depend on $P$.

\smallskip\noindent\emph{Coincidence of the inflated spaces.}
Let $F$ act on $k[P]$ by $\chi(x)$ times left translation by $v(x)$
on the reference side and by $v'(x)$ on the competing side.
The two actions pull back to the same action on $\Gamma$.
Precomposition by $B^n,S^n,A^n$ now preserves the corresponding
derivation spaces, since the coefficients return. Filter derivations
by requiring values in successive powers of $I$. Each coefficient
quotient is a sum of copies of the scalar character since group
translation acts trivially there. For a free group, arbitrary generator
values lift, so the corresponding graded piece is the full derivation
space with these quotient coefficients. For $\Gamma$ we only have
an injection into that space, enough for an upper bound. Indeed the
kernel of reduction consists precisely of derivations valued in the
next power. These comparisons commute with the returns.

Let $R,D$ be the characteristic polynomials of the $m$-th powers of
the companion matrices of $g,h$, respectively, over $\F_p$. Taking
ones on the subdiagonal and the negatives of the lower coefficients
in ascending order in the last column gives
\begin{equation}\label{eq:powered}
\begin{array}{c|cc}
p=317 & u^3-40u^2-31u-1 & u^3+31u^2+40u-1, \\
p=13  & u^4+3u^3-u^2-6u+1 & u^4-6u^3-u^2+3u+1,
\end{array}
\end{equation}
with $R$ first. The Euclidean algorithm gives
$\gcd((u-1)R,D)=1$ in each row. Further $p^a$-th powering preserves
these polynomials since Frobenius permutes the roots with multiplicity.
Put $L_0=(u-1)R$. Multiplying graded characteristic polynomials, the
ambient polynomial divides $(L_0D)^{|P|}$, while both inflated
subspaces have polynomial $L_0^{|P|}$. Each is contained in the
primary summand for the irreducible factors of $L_0$. Its dimension
is at most $r|P|$ by coprimality. Both subspaces have that dimension,
so coincide, with no diagonalizability assumption. In particular
every reference twisted derivation vanishes on $C$, because its
pullback agrees with one through $\pi$.

\smallskip\noindent\emph{Removing the character.}
Fix $w\in C$ and $r_0$ as above. Before the invariant refinement,
refine $r_0$ diagonally by abelianization modulo $p^s$. Choose $s$
large enough to separate any two prefixes of $w$, including the
empty and full prefixes, with distinct $\chi$-values. This is possible
since such prefixes have different integral exponent vectors and
there are only finitely many. The refinement still kills $C$.
Now form $v$ as above. Give one generator the derivative value
$[1_P]$ and the others zero. Its value at $w$ is a zero sum of
terms $\pm\chi(u)[v(u)]$, with the signed prefix rule above.
Within each coordinate of $k[P]$ all contributing prefixes have
the same nonzero scalar. Divide in each coordinate \emph{before}
projecting to $P_0$. Thus the ordinary indicator derivation for
that generator, with values in $\F_p[P_0]$ under left translation
by $r_0$, vanishes on $w$. This holds for every $w\in C$ even though
the refinement may depend on $w$.

\smallskip\noindent\emph{Discrete kernel.}
Let $N$ be the intersection of the kernels of all finite $p$-group
quotients killing $C$. For any such indicator derivation $\delta$,
the homomorphism $x\mapsto(\delta(x),r_0(x))$ into the finite
$p$-group $\F_p[P_0]\rtimes P_0$ kills $C$. Taking its image shows
that $\delta$ vanishes on $N$. A shortest nonempty reduced word in
$N$ would be cyclically reduced by normality. Invert or rotate it
to start with a positive generator. Its proper prefixes are distinct
modulo $N$ by minimality. Separate them simultaneously in a finite
diagonal quotient killing $C$ (the trivial quotient suffices for a
single prefix). The indicator for the first letter has coefficient
$+1$ at the identity. No other proper prefix contributes there and
a terminal inverse of that letter is excluded by cyclic reduction.
This contradicts vanishing. Thus $C\subseteq N=1$.

Now $\ker\pi\subseteq\ker q$, so $q$ factors through $\pi$ by a
surjective endomorphism of $F$, invertible by Hopficity. This proves
equality of kernels. Equivalently there is a unique change of basis
$e$ with $\pi=eq$. It satisfies $Se=eB$ and $e_{\rm ab}=1$ by
surjectivity and normalization. The isomorphism of split products
$(qx,j)\mapsto(\pi x,j)$ at every integer height fixes marked time.
For $K$ this uses the $\mu$ section, with no assertion that it fixes
$t=xY$ in the $\Phi$ coordinates. The maps themselves can differ,
as seen by applying a nontrivial inner change of free basis.
\end{proof}

\subsection{Meridional rank of the \texorpdfstring{$W$}{W} quotient and relative \texorpdfstring{$s$}{s}-cobordisms}\label{subsec:rank-scob}

\begin{proposition}\label{prop:scob}
For $W$, and under the hypotheses of Theorem~\ref{thm:knot-covers} for $K$, any two smooth homotopy-ribbon disk exteriors $X_1,X_2\subset B^4$ are topologically $s$-cobordant relative to their common boundary $Z$, and for each integer $n\ge 2$ the corresponding $n$-fold cyclic branched covers $\Sigma_n(B^4,D_1)$ and $\Sigma_n(B^4,D_2)$ are topologically $s$-cobordant relative to $\Sigma_n(S^3,K_0)$.
\end{proposition}

\begin{proof}
Use the image of the same marked meridian $s_0$ as time in each
exterior. Restriction to height zero is onto. Normalizing its target
basis does not change the kernel. Every kernel element has height
zero, so equality there gives equality on zero surgery and pulling
back gives equality on the knot group.
By Lemma~\ref{lem:free}, Lemma~\ref{lem:reciprocal} and Proposition~\ref{prop:unique-kernel}, $X_1$ and $X_2$ are aspherical and the boundary inclusions $\iota_1,\iota_2\colon Z\hookrightarrow X_1,X_2$ induce surjections on $\pi_1(Z)=\Gamma\rtimes\langle s_0\rangle$ with the same kernel $\ker q\le\Gamma$ (hence also the same kernel on $\pi_1(E_{K_0})$ and mark-preservingly isomorphic free-by-cyclic groups $F_r\rtimes_B\langle s\rangle$ with $s$ the image of $s_0$). The mapping torus of a cellular homotopy equivalence on $\bigvee^r S^1$ realizing $B$ is a finite two-dimensional $K(F_r\rtimes_B\langle s\rangle,1)$. By Bestvina, Fujiwara and Wigglesworth~\cite[Theorem~1.1]{BFW19}, every mapping torus of an automorphism of a finite-rank free group satisfies the $K$- and $L$-theoretic Farrell--Jones conjectures, hence satisfies both the Whitehead-group vanishing and assembly-map isomorphism hypotheses noted in Conway~\cite[Remark~1.11, p.~4580]{Conway24}. Applying Conway~\cite[Corollary~1.8, p.~4579]{Conway24} yields a compact topological five-dimensional $s$-cobordism $(W^5;X_1,X_2)$ restricting to the product $Z\times[0,1]$ along their common boundary ($\partial W^5=X_1\cup(Z\times[0,1])\cup X_2$).

For any $n\ge 2$, take the $n$-fold unbranched cyclic cover $\widetilde{W}_n^5\to W^5$ defined by $\htmap\bmod n$, which restricts on $Z\times[0,1]$ to $\widetilde{Z}_n\times[0,1]$. Both end inclusions $\widetilde{X}_{1,n},\widetilde{X}_{2,n}\hookrightarrow\widetilde{W}_n^5$ remain homotopy equivalences with vanishing Whitehead torsion (lifting homotopy inverses and applying finite-index transfer of Whitehead torsion). Inside $\widetilde{Z}_n\times[0,1]$, the surgery solid torus $D\times S^1\subset Z$ lifts to a single solid torus $D\times S^1$ whose $S^1$ factor is the $n$-th power of the meridian; gluing $(D\times D^2)\times[0,1]$ along $(D\times S^1)\times[0,1]$ caps $\widetilde{X}_{1,n}$ and $\widetilde{X}_{2,n}$ to $\Sigma_n(B^4,D_1)$ and $\Sigma_n(B^4,D_2)$ while extending the boundary collar to $\Sigma_n(S^3,K_0)\times[0,1]$. The gluing is along collared cofibrations. The end inclusions are homotopy equivalences on each piece and on their intersection, hence also on the union by the homotopy gluing lemma. The sum formula for Whitehead torsion adds the two end torsions and subtracts the intersection torsion after mapping to the group of the union. All three vanish, the cap and intersection inclusions being products. This gives the relative topological $s$-cobordism of the branched covers.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:fusion} and~\ref{thm:w-rigid} for $W$]
Propositions~\ref{prop:w-page}, \ref{prop:unique-kernel} and~\ref{prop:scob} establish genus-four fibering of $W$, marked-kernel uniqueness with target~\eqref{eq:w-group}, and the relative $s$-cobordisms. To determine the meridional rank of $(F(a,b,c,d)\rtimes_P\langle t\rangle,t)$, send $t\mapsto(1,2,0,3,4)$ in one-line permutation notation on $\{0,1,2,3,4\}$, send $a$ respectively to $(1,2,3,4,0)$ and $(2,3,1,4,0)$, and define $b,c,d$ by successive $t$-conjugation. Direct multiplication in \w{quotient.py} verifies $t d t^{-1}=P(d)$ in both maps, image order~$60$ ($A_5$), and orders~$3$ and~$5$ respectively on $d t^2$. If two signed conjugates of $t$ generated $F_4\rtimes_P\langle t\rangle$, replacing any inverse generator by its inverse would give two positive conjugates of $t$ generating the group; in each $A_5$ quotient their images would be a transitive pair of $3$-cycles on five points, whose supports must intersect in a single point. Because any two ordered pairs of $3$-cycles on five points meeting in one point are conjugate in $S_5$ by relabeling from the common point along both cycles, the two homomorphisms onto $A_5$ would differ by conjugation in $S_5$, contradicting the distinct orders~$3$ and~$5$ of $d t^2$. Conversely, under $x_i\mapsto T(Y_i)t$, the three meridians $x_1,x_8,x_{10}$ satisfy $x_1=t$, $x_8 t^{-1}=\w{cDccDCBaBccDD}$ and $x_{10}t^{-1}=\w{cD}$; Stallings folding of these two height-zero words together with their $P^{\pm 1}$-shifts recovers the full four-petal rose on $\{a,b,c,d\}$. Hence $\mr(F_4\rtimes_P\langle t\rangle,t)=3$. By Definition~\ref{def:conventions}(2), every ribbon disk for $W$ has at least $3-1=2$ saddles, which together with Proposition~\ref{prop:upper} proves $\rf(W)=2$.
\end{proof}

\section{All-degree cyclic branched covers for \texorpdfstring{$(G,\mu)$}{(G, mu)} and \texorpdfstring{$K$}{K}}\label{sec:covers}

\subsection{Planar arc-and-link weights and word-hyperbolicity}\label{subsec:weights}

Let $r_1,\dots,r_m$ be cyclically reduced words with prescribed exponents $e_1,\dots,e_m\ge 1$, so that each polygon face of a planar diagram reads $r_q^{e_q}$ or its inverse. Number the letter slots of the concatenation $r_1\cdots r_m$ from~$1$ to~$M$. A positive dart $i\in\{1,\dots,M\}$ emits the $i$-th letter along a positively oriented face boundary, while $-i$ emits its inverse along the reversed face step; let $s$ advance one cyclic step along the same root $r_q$ in the direction of the sign ($s(j)=t$ and $s(-t)=-j$ when $t$ follows $j$ cyclically on $r_q$).

\begin{lemma}\label{lem:ledger}
Fix an integer $D>0$, signed integer slot weights $L_i=L_{-i}\in\Z$ ($1\le i\le M$), and positive symmetric end costs $A(i,j)=A(j,i)>0$ for distinct darts $i\neq j$ emitting the same letter, satisfying:
\begin{enumerate}
\item Every polygon face $f$ of type $r_q^{\pm e_q}$ has total slot weight $\mathrm{weight}(f)=e_q\sum_{i\in r_q} L_i\ge D$.
\item For every distinct matching pair $i\neq j$ and every common emitted prefix of length $a\ge 1$, setting $i_b=s^b(i)$ and $j_b=s^b(j)$ ($0\le b<a$), one has
\[
A(i,j)+\sum_{b=0}^{a-1}(L_{i_b}+L_{j_b})+A(-i_{a-1},-j_{a-1})\le D,
\]
and advancing $(i_b,j_b)$ eventually reaches an emitted-letter mismatch.
\item In the directed link graph with edges $i\to s(-j)$ of cost $A(i,j)$ ($i\neq j$ matching), every closed walk of length at least~$3$ (allowing repeated vertices) has total cost at least~$D$.
\end{enumerate}
Then no reduced spherical diagram without equal-phase folds exists, and every reduced disk diagram without equal-phase folds $\Delta$ whose boundary $\partial\Delta$ is a simple closed curve satisfies
\begin{equation}\label{eq:ledger}
D+\sum_{f\subset\Delta}\big(\mathrm{weight}(f)-D\big) \;\le\; \sum_{\partial\Delta} L_i - J_\partial,
\end{equation}
where $J_\partial\ge 0$ sums the end costs $A$ of internal arcs meeting $\partial\Delta$.
\end{lemma}

\begin{proof}
Orient $S^2$ so that every face boundary is read counterclockwise. Along any shared directed step $u\to v$ separating two face sides reading darts $i$ and $j$, both sides emit the edge label of $u\to v$; if the two faces have opposite attaching orientations at the same signed root phase, then $i=j$ (an inverse dipole or fold, including whole-root shifts on $r_q^{e_q}$), while self-contact of one face across $u\to v$ reverses boundary orientation and hence sign ($i\neq j$). Thus in a reduced diagram without folds, every shared interior step satisfies $i\neq j$. No interior vertex has degree~$1$ because the roots are cyclically reduced.

On a disk diagram $\Delta$ with simple boundary circuit $\partial\Delta$ ($V_\partial=E_\partial\ge 1$), retain all boundary vertices and suppress all interior vertices of degree~$2$ (connectedness of $\Delta$ rules out detached bivalent loops). Let $I,E,F$ count remaining interior vertices (each of degree $d\ge 3$), maximal interior arcs and faces; Euler's formula $(V_\partial+I)-(E_\partial+E)+F=1$ gives $F+I=E+1$. An interior arc $u_0\to\cdots\to u_a$ of $a\ge 1$ edges starting with matching darts $(i,j)$ ends along $u_a\to u_{a-1}$ with outgoing darts $(-i_{a-1},-j_{a-1})$, so condition~(2) bounds its slot weights plus its two end charges by~$D$. Around each interior vertex $u$ of degree $d\ge 3$, crossing an incident arc from dart $i_1$ to matching dart $j_1$ (charging $A(i_1,j_1)$) enters $u$ along the second face as $-j_1$ and leaves along the next corner as $s(-j_1)$, tracing a closed walk of length $d\ge 3$ of cost at least~$D$ by condition~(3). Summing condition~(2) over all $E$ interior arcs yields
\[
\Big(\sum_{f\subset\Delta}\mathrm{weight}(f)-\sum_{\partial\Delta} L_i\Big) + D I + J_\partial \;\le\; D E = D(F+I-1),
\]
which rearranges to~\eqref{eq:ledger}. On a fold-free sphere ($V_\partial=E_\partial=0,\,J_\partial=0$), a diagram with $I=0$ would be a single bivalent circuit giving an infinite periodic match excluded by condition~(2), while for $I\ge 1$ the same summation with $F+I=E+2$ gives $2D+\sum_f(\mathrm{weight}(f)-D)\le 0$, contradicting condition~(1).
\end{proof}

Applying Lemma~\ref{lem:ledger} to $(r_1,r_2)=(W_0,\mu)$ with exponents $(1,n)$ ($n\ge 2$), the \w{Area} certificate in Appendix~\ref{app:price} has $D=100$, root weight sums $(101,51)$ (so $51n\ge 102>100$ for all $n\ge 2$), and maximum slot weight $\max L_i=25$, with all prefix and Dijkstra closed-walk checks independent of~$n$ (\w{covers.py}). For any nonempty freely reduced null word $w$ in $Q_n$, take a minimum-area van Kampen diagram for a shortest nonempty null subword. Its boundary is simple, since a repeated boundary vertex would exhibit a shorter null subword. An equal-phase fold cancels two oppositely read copies of one relator, contradicting minimality even for a shift by a full root. Thus for this disk $\Delta$, if $\Delta$ has $f$ faces of type $W_0$ and $p$ faces of type $\mu^n$,~\eqref{eq:ledger} yields $f+(51n-100)p\le 25|\partial\Delta|-100$. Iteratively excising shortest null subwords and freely reducing bounds the total van Kampen area of $w$ by $25|w|$, so $Q_n$ and its finite-index subgroup $K_n$ are word-hyperbolic by the linear isoperimetric inequality~\cite[Chapter~III.H, Theorem~2.9]{BH99}.

\subsection{Automaton potentials and embedded free subgroups}\label{subsec:powers}

\begin{lemma}\label{lem:potential}
Under the hypotheses of Lemma~\ref{lem:ledger}, let $\mathcal{A}$ be a finite directed graph with letter-labeled edges. Suppose there exists an integer potential $0\le V(u,i)<D$ on vertex-dart pairs $(u,i)$ such that
\begin{equation}\label{eq:potential}
V(v,s(i))\ge V(u,i)+L_i\quad(u\xrightarrow{\mathrm{letter}(i)}v),\qquad V(u,s(-j))\ge V(u,i)-A(i,j)
\end{equation}
for every edge of $\mathcal{A}$ matching dart~$i$ and every link transition $i\to s(-j)$. Then no nonempty freely reduced directed walk in $\mathcal{A}$ represents the identity in the presented group.
\end{lemma}

\begin{proof}
If a freely reduced walk in $\mathcal{A}$ represents~$1$, pass to a shortest nonempty contiguous subwalk representing~$1$ (which need not be a closed walk in $\mathcal{A}$). Its minimum-area van Kampen disk $\Delta$ has a simple counterclockwise boundary circuit $w_0\to w_1\to\cdots\to w_k=w_0$ ($k\ge 1$) labeled by an $\mathcal{A}$-walk $u_0\to u_1\to\cdots\to u_k$, with interior incident faces reading darts $i_0,\dots,i_{k-1}$. At each intermediate boundary vertex $w_q$ ($1\le q\le k-1$), advancing counterclockwise around the face of $i_{q-1}$ starts the interior fan at $s(i_{q-1})$, steps clockwise across any incident interior arcs via $p\to s(-j)$ (subtracting $A(p,j)$), and exits along $w_q\to w_{q+1}$ at dart $i_q$. Summing~\eqref{eq:potential} across all $k$ boundary edges and the $k-1$ intermediate fans (omitting the nonnegative fan charge at $w_0$ since $A>0$) telescopes to
\[
\sum_{\partial\Delta} L_i - J_\partial \;\le\; V(u_k,s(i_{k-1})) - V(u_0,i_0) \;\le\; (D-1)-0 \;<\; D,
\]
contradicting~\eqref{eq:ledger} and $\mathrm{weight}(f)\ge D$.
\end{proof}

To test a pair of powers $(x^p,y^q)$, build $\mathcal{A}$ on base vertex~$0$: when both exponents are fixed, attach a directed cycle of length~$p$ labeled $x$ (with reverse edges labeled $X$) and a disjoint-interior cycle of length~$q$ labeled $y$ (with reverse edges labeled $Y$); when a row specifies a threshold $\ge p$ or $\ge q$, use four separate interior-disjoint directed cycles from~$0$ to~$0$ for $x,X,y,Y$ and attach a same-letter self-loop at the penultimate vertex of each threshold cycle. Every freely reduced word in the allowed powers expands to a freely reduced walk in $\mathcal{A}$. Initializing $V\equiv 0$ and relaxing~\eqref{eq:potential} to stability in \w{covers.py} certifies the nine tables $\mathrm{F}0$--$\mathrm{F}8$ in Appendix~\ref{app:price}, summarized in Table~\ref{tab:powers} (where $L_1,L_2$ denote per-root weight sums, $\mathrm{F}7$--$\mathrm{F}8$ omit $\mu$, and $\mathrm{F}3$ replaces $W_0$ by $R_0=\w{xYXYxyXYxxxYYYx}$, which defines the same quotient $Q_2$ since $R_0$ is the cyclic reduction of $\mu g\,\w{xxxYYYY}\,g^{-1}$, and $\mu=\mu^{-1}$ modulo $\mu^2$).

\begin{table}[htbp]
\caption{Summary of finite potential certificates $\mathrm{F}0$--$\mathrm{F}8$ for power subgroups.}\label{tab:powers}
\begin{tabular}{ccccrrrr}
\toprule
Certificate & $p$ & $q$ & Quotient & $D$ & $L_1$ & $L_2$ & $\max V$ \\
\midrule
$\mathrm{F}0$ & $1$     & $\ge 5$ & $Q_{n\ge 2}$ & $112$  & $112$   & $56$   & $64$ \\
$\mathrm{F}1$ & $\ge 4$ & $1$     & $Q_{n\ge 2}$ & $28$   & $28$    & $14$   & $18$ \\
$\mathrm{F}2$ & $2$     & $2$     & $Q_{n\ge 2}$ & $28$   & $28$    & $14$   & $21$ \\
$\mathrm{F}3$ & $1$     & $3$     & $Q_2$        & $84$   & $84$    & $42$   & $48$ \\
$\mathrm{F}4$ & $2$     & $\ge 3$ & $Q_{n\ge 2}$ & $182$  & $182$   & $91$   & $91$ \\
$\mathrm{F}5$ & $2$     & $1$     & $Q_{n\ge 3}$ & $2772$ & $3024$  & $1008$ & $1260$ \\
$\mathrm{F}6$ & $1$     & $3$     & $Q_{n\ge 3}$ & $1120$ & $1260$  & $420$  & $640$ \\
$\mathrm{F}7$ & $1$     & $2$     & $G$          & $462$  & $616$   & $0$    & $196$ \\
$\mathrm{F}8$ & $3$     & $1$     & $G$          & $9198$ & $12376$ & $0$    & $4808$ \\
\bottomrule
\end{tabular}
\end{table}

Inside any rank-two free group $F(u,v)$, $\langle u^a,v^b\rangle\cong F_2$ for all $a,b\ge 1$. Hence freeness of $(p,q)$ implies freeness of $(ap,bq)$ for all $a,b\ge 1$, and freeness in a quotient $Q_n$ implies freeness in $G$. In particular, $x^n,y^n\in K_n$ freely generate $F_2$ for $n=2$ by $\mathrm{F}2$, for $n=3$ via $\langle x^3,y^3\rangle\le\langle x,y^3\rangle$ ($\mathrm{F}6$), and for all $n\ge 4$ via $\langle x^n,y^n\rangle\le\langle x^n,y\rangle$ ($\mathrm{F}1$). More generally, $\mathrm{F}0$ and $\mathrm{F}1$ settle all pairs with $p\ge 4$ or $q\ge 5$ in every $Q_{n\ge 2}$. Within $\{1,2,3\}\times\{1,2,3,4\}$, if $p\mid 3$ and $q\mid 4$ ($3=ap,\,4=bq$), then $((x^p)^a(y^q)^{-b})^n=(x^3y^{-4})^n=(g^{-1}\mu g)^n=1$ in $Q_n$ is a nontrivial relation; if $p\nmid 3$ or $q\nmid 4$, then $p=2$ or $q=3$, which for $n\ge 3$ follows from $(2,1)$ ($\mathrm{F}5$) and $(1,3)$ ($\mathrm{F}6$), and for $n=2$ follows outside $(2,1)$ from $\mathrm{F}2$ for $(2,2)$, $\mathrm{F}4$ for $(2,3),(2,4)$, and $\mathrm{F}3$ for $(1,3),(3,3)$. In $G$, $\mathrm{F}7$ covers $(1,2),(1,4),(3,2),(3,4)$ and $\mathrm{F}8$ covers $(3,1)$, leaving only $(1,1)$ where $W_0(x,y)=1$. This proves Theorem~\ref{thm:group-covers}(2).

\subsection{The single-cap classifying space, acyclicity, and rank two at \texorpdfstring{$n=2$}{n=2}}\label{subsec:classifying}

For $n\ge 2$, construct a finite two-dimensional CW complex $Y_n$ with $n$ vertices $\Z/n\Z$, directed edges $x_j\colon j\to j+3$ and $y_j\colon j\to j+2$ ($j\in\Z/n\Z$), $n$ two-cells attached along the lifts of $W_0$ starting at each sheet $j\in\Z/n\Z$, and \emph{one} two-cell attached along the lift of $\mu^n$ starting at sheet~$0$. Before the final cap, the two-complex has fundamental group $N_n=\ker(\htmap\bmod n\colon G\twoheadrightarrow\Z/n\Z)$. Because $\htmap(\mu)=1$, $\{1,\mu,\dots,\mu^{n-1}\}$ is a transversal for $N_n$ in $G$, and every conjugate $(k\mu^m)\mu^n(k\mu^m)^{-1}=k\mu^n k^{-1}$ ($k\in N_n$) already lies in $\nn{\mu^n}_{N_n}$. Thus $\pi_1(Y_n)\cong K_n$ and $\chi(Y_n)=n-2n+n+1=1$.

In any combinatorial spherical map $S^2\to Y_n$, an oriented edge of $Y_n^{(1)}$ and a signed $W_0$-slot uniquely determine the sheet and lifted $W_0$-cell; for the single $\mu^n$-cap, distinct copies of $\mu$ begin at distinct sheets because $\htmap(\mu)\equiv 1\pmod n$, so an oriented edge and signed $\mu$-slot again determine the unique slot of the $\mu^n$-cell. Equal-phase contacts on $S^2$ are therefore genuine cellular folds across the same two-cell of $Y_n$. Lemma~\ref{lem:ledger} and the \w{Area} certificate therefore imply that every spherical diagram folds. This is diagrammatic reducibility. Since a folding edge also gives a folding vertex, vertex asphericity and hence $\pi_2(Y_n)=0$ follow as in Harlander and Rosebrock~\cite[\S2]{HR19}; since $\dim\widetilde{Y}_n=2$, Hurewicz and Whitehead imply that $\widetilde{Y}_n$ is contractible and $Y_n$ is a finite two-dimensional $K(K_n,1)$. Deleting the $n-1$ duplicate $\mu^n$-lifts is essential for this asphericity. Any nontrivial finite subgroup of $K_n$ would contain a cyclic group of prime order having nonvanishing cohomology in arbitrarily high degrees, contradicting $\dim Y_n=2$, so $K_n$ is torsion-free.

Using $G\cong F_5\rtimes_B\langle\mu\rangle$, killing $\mu^n$ equates each fiber generator with its $B^n$-image, giving $H_1(K_n;\Z)\cong\coker(B_{\mathrm{ab}}^n-I_5)=\coker(\Phi_{\mathrm{ab}}^n-I_5)$. Because $|\Res(f_K,f_K^*)|=1$, no root of $f_K$ is a root of unity, so $H_1(K_n;\Z)$ is finite for every $n\ge 2$. Since $C_3(Y_n;\Z)=0$, $H_2(K_n;\Z)=\ker(\partial_2\colon C_2(Y_n;\Z)\to C_1(Y_n;\Z))$ is free abelian, and $\chi(Y_n)=1$ forces $\operatorname{rank}_\Z H_2(K_n;\Z)=0$, whence $H_k(K_n;\Z)=0$ for all $k\ge 2$ and $\widetilde{H}_*(K_n;\Q)=0$. At $n=2$, $|f_K(1)f_K(-1)|=|1\cdot(-1)|=1$ gives $|\det(\Phi_{\mathrm{ab}}^2-I_5)|=1$, so $H_1(K_2;\Z)=0$ and $K_2$ is integrally acyclic.

Moreover, at $n=2$ the Schreier transversal $\{1,x\}$ gives free generators $a=x^2,\,b=y,\,c=xyX$ for $\ker(F(x,y)\to\Z/2\Z)$, on which the two lifts of $W_0$ and the single cap $\mu^2$ rewrite to
\[
u_0=\w{CBcbbbAAca},\qquad v_0=\w{aBACabAcccAb},\qquad z_0=\w{caBACabCB}
\]
(the second lift $x\mu^2 x^{-1}$ is a cyclic rotation of $z_0$). Replacing $v_0$ by $C z_0^{-1} c v_0$ and substituting $a\mapsto A$ gives, up to cyclic rotation, inversion and order, the three relators $\w{cccabCbca}$, $\w{cAbaCbcBa}$ and $\w{cbbbaacACB}$. Applying the free-group automorphism $(a,b,c)\mapsto(\w{CCa},\w{bc},c)$ reduces the first relator cyclically to $\w{cabba}$, giving $c=\w{ABBA}$. Substitution and cyclic reduction give the remaining lengths $36,33$. A further free basis change $a\mapsto u v^{-1},\,b\mapsto v$ followed by cyclic reduction gives lengths $35,32$, as an unordered pair agreeing with \w{covers.py}. Thus $K_2$ is generated by two elements, while $\langle x^2,y^2\rangle\cong F_2\le K_2$ (or $K_2\neq 1$ with $H_1(K_2;\Z)=0$) rules out cyclic generation, proving rank~$2$. If two signed conjugates of $\mu$ generated $G$, their images in $Q_2$ would be two elements $\tau_1,\tau_2$ of odd height satisfying $\tau_1^2=\tau_2^2=1$, forcing the even-height subgroup $K_2=\langle\tau_1\tau_2\rangle$ to be cyclic, a contradiction. Hence $\mr(G,\mu)\ge 3$, completing Theorem~\ref{thm:group-covers}.

\subsection{Asphericity and boundary kernels of four-ball branched covers}\label{subsec:branched-asph}

Let $D\subset B^4$ be any smooth homotopy-ribbon disk for $K$ under the hypotheses of Theorem~\ref{thm:knot-covers}(2), with exterior $X=B^4\setminus\nu(D)$ of marked group $(G,\mu)$ by Propositions~\ref{prop:k-free} and~\ref{prop:unique-kernel}. Since $\mr(G,\mu)\ge 3$ and $K$ has genus $5>0$, Definition~\ref{def:conventions}(2) excludes zero-band and one-band ribbon disks for $K$. For each $n\ge 2$, the $n$-fold cyclic branched cover $U_n=\Sigma_n(B^4,D)$ is obtained from the $n$-fold unbranched height cover $\widetilde{X}_n$ by gluing $D\times D^2$ along the lifted solid torus $D\times S^1$ ($\{*\}\times S^1$ representing $\mu^n$), so $\pi_1(U_n)\cong K_n$, $\chi(U_n)=n(\chi(B^4)-\chi(D))+\chi(D)=1$, and boundary surjectivity $\pi_1(E_K)\twoheadrightarrow\pi_1(X)$ passes to index-$n$ subgroups and fillings to give $\pi_1(\partial U_n)\twoheadrightarrow K_n$.

Set $R_n=\Z[K_n]$. Because $\widetilde{U}_n$ is simply connected and its pullback boundary $\widetilde{\partial U_n}$ is connected, the relative splitting and Poincar\'e--Lefschetz duality argument of Lemma~\ref{lem:free} reduces $C_*(\widetilde{U}_n)$ up to chain homotopy to a finite free right-$R_n$ complex $0\to R_n^{b_2}\xrightarrow{d_2} R_n^{b_1}\xrightarrow{d_1} R_n^{b_0}\to 0$ with $b_0-b_1+b_2=\chi(U_n)=1$, $H_0\cong\Z$ and $H_1=0$. Comparing $R_n^{b_2}\xrightarrow{d_2} R_n^{b_1}\xrightarrow{d_1} R_n^{b_0}\twoheadrightarrow\Z$ with the exact free resolution $0\to R_n^{c_2}\to R_n^{c_1}\to R_n^{c_0}\twoheadrightarrow\Z$ from $\widetilde{Y}_n$ ($c_0-c_1+c_2=\chi(Y_n)=1$) via Schanuel's lemma twice gives $\operatorname{im}(d_2)\oplus R_n^{c_1+b_0}\cong R_n^{c_2+b_1+c_0}$. Thus $\operatorname{im}(d_2)$ is projective, $R_n^{b_2}\cong H_2(\widetilde{U}_n)\oplus\operatorname{im}(d_2)$, and adding $R_n^{c_1+b_0}$ yields $H_2(\widetilde{U}_n)\oplus R_n^B\cong R_n^B$ where $B=c_2+b_1+c_0=b_2+c_1+b_0$. Embedding $R_n\hookrightarrow\Z[K_n\times\Z]$ and completing along projection $K_n\times\Z\to\Z$ embeds $R_n$ into a Novikov ring that is von Neumann finite by Kochloukova~\cite[Theorem~1]{Ko06}, so every split surjection $R_n^B\twoheadrightarrow R_n^B$ is an isomorphism and $H_2(\widetilde{U}_n)=0$. Hence $\widetilde{U}_n$ is contractible and $U_n$ is aspherical. The following proposition completes Theorem~\ref{thm:knot-covers}.

\begin{proposition}\label{prop:inf-h1}
Under the hypotheses of Theorem~\ref{thm:knot-covers}(2), for every $n\ge 2$ the normal subgroup $N_{\partial,n}=\ker(\pi_1(\partial U_n)\twoheadrightarrow K_n)$ satisfies $\dim_\Q H_1(N_{\partial,n};\Q)=\infty$.
\end{proposition}

\begin{proof}
The connected pullback boundary $\widetilde{\partial U_n}\subset\widetilde{U}_n$ is a regular $K_n$-cover of $\partial U_n$ with $\pi_1(\widetilde{\partial U_n})=N_{\partial,n}$, so $H_1(N_{\partial,n};\C)\cong H_1(\widetilde{\partial U_n};\C)$. Contractibility of $\widetilde{U}_n$, noncompact Poincar\'e--Lefschetz duality on $(\widetilde{U}_n,\widetilde{\partial U_n})$, and the $K_n$-equivariant proper homotopy equivalence $\widetilde{U}_n\simeq_p\widetilde{Y}_n$ lifted from a homotopy equivalence $U_n\simeq Y_n$ of finite $K(K_n,1)$ complexes yield
\[
H_1(N_{\partial,n};\C)\;\cong\; H_2(\widetilde{U}_n,\widetilde{\partial U_n};\C)\;\cong\; H_c^2(\widetilde{U}_n;\C)\;\cong\; H_c^2(\widetilde{Y}_n;\C).
\]
Because $\dim\widetilde{Y}_n=2$, $H_c^2(\widetilde{Y}_n;\C)=C_c^2(\widetilde{Y}_n;\C)/\delta_1(C_c^1(\widetilde{Y}_n;\C))$. Inside $\ell^2 C^2(\widetilde{Y}_n)$, orthogonal projection onto $\mathcal{H}^2=\ker(\delta_1^*\colon\ell^2 C^2(\widetilde{Y}_n)\to\ell^2 C^1(\widetilde{Y}_n))=(\operatorname{im}\delta_1)^\perp$ annihilates $\delta_1(C_c^1(\widetilde{Y}_n;\C))$ and maps the dense subspace $C_c^2(\widetilde{Y}_n;\C)$ onto a dense subspace of $\mathcal{H}^2$. Since $K_n$ is infinite, $b_0^{(2)}(\widetilde{Y}_n)=0$, and L\"uck's $L^2$-Euler--Poincar\'e formula~\cite[Theorem~1.35(2) and~(8)]{Luck02} gives von Neumann dimension $\dim_{\mathcal{N}(K_n)}\mathcal{H}^2=b_2^{(2)}(\widetilde{Y}_n)=\chi(Y_n)+b_1^{(2)}(\widetilde{Y}_n)\ge 1$. In the cellular orthonormal basis, a nonzero $K_n$-equivariant orthogonal projection has a positive diagonal entry repeated across all infinitely many $K_n$-translates, so $\dim_\C\mathcal{H}^2=\infty$. Because no finite-dimensional subspace of $\mathcal{H}^2$ can be dense, $\dim_\C H_c^2(\widetilde{Y}_n;\C)=\infty$, and scalar extension from $\Q$ to $\C$ gives $\dim_\Q H_1(N_{\partial,n};\Q)=\infty$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

The following checks use Python with assertions enabled. The proof inputs for the core calculations appear in Table~\ref{tab:fissions} and Appendix~\ref{app:certs}. Separate archival checks use additional control diagrams and files. The external topology computations rely on the named software and may use different retriangulations across runs.
\begin{enumerate}
\item \emph{Rotation systems and movies (\w{movie.py}).} Checks spherical Euler characteristics, distinctness of band faces and edges, all $78$ and $153$ Reidemeister face moves on $W$ and $M$ to terminal three- and four-component unlinks (plus an older three-band control movie on $W$), rejection of all $78+153=231$ single-move deletions and $13$ bit/twist mutations, and the single Type~I curl removal on smoothed $L$.
\item \emph{Determinants, dihedral cocycles, and Magnus exclusions (\w{knots.py}).} Computes reduced Fox determinants for $6_1$ ($9$), \w{18nh\_00000601} ($25$), mirrored $9_{42}$ ($7$), $W$ ($121$), $M$ ($9$) and $K$ ($1$); verifies the unique mod-$3$ coloring of $M$, the $\F_2$ crossed-homomorphism ranks $(5,4,4)$ of~\eqref{eq:m-dims}, the cofacial arc equalities $(59,26),(7,79),(43,53)$ giving $h=2$, the mod-$317$ cubic rank mismatch $(18,19)$ on $W$ (control $(18,18)$), and the mod-$19$ quadratic rank mismatch $(195,195,196)$ on $66$-row smoothed $L$.
\item \emph{Page, folds and spectra (\w{quotient.py}).} Checks $HJ=JH=1$, $PQ=QP=1$ with $Q=(\w{abcBBccDcBBa},a,b,c)$, inverse basis $V$, all $19$ Wirtinger equations, writhe~$-1$ and~\eqref{eq:w-long} on $W$, the $108$ Reidemeister--Schreier substitutions across $-3\le k<3$, the two order-$60$ permutation quotients with orders $3$ and $5$ on $dt^2$, Stallings folding of $\{x_1,x_8,x_{10}\}$, all $66$ Wirtinger equations, zero longitudes and rose folding of \w{Lmap} on $L$, the shift elimination to $\Phi$ in~\eqref{eq:min-semidirect}, and the target polynomials and powered coprimality of Table~\ref{tab:spectra} and~\eqref{eq:powered}.
\item \emph{Both based returns.} Propagate the eight words in
Appendix~\ref{app:kpage}, fold and check both substitutions
and all retained labels as in Section~\ref{subsec:k-page}. For
each knot compute~\eqref{eq:returns} on the page and the target,
check the nonzero longitude row, then power the two companion
matrices and take the gcd in~\eqref{eq:powered}. This finite part
does not quantify over competing epimorphisms or finite quotients.
\item \emph{Cover diagrams and parity reduction (\w{covers.py}).} Verifies the Schreier lifts and elimination of $K_2$ to a two-generator presentation with relator lengths $32$ and $35$, all prefix inequalities and saturated three-step Dijkstra closed walks for the \w{Area} table and $\mathrm{F}0$--$\mathrm{F}8$, potential convergence $0\le V<D$ on~\eqref{eq:potential}, and rejection of $27$ perturbed thresholds and weights.
\item \emph{Optional external topology libraries (\w{regina\_replay.py} and \w{geometry.py}).} Corroborates the $78$- and $153$-step movies in Regina~7.4 (Python package 7.4.1)~\cite{Regina}, and reports the $22$- and $35$-tetrahedron simplicial isomorphisms in SnapPy~3.3.2~\cite{SnapPy} and the bigraded $\F_2$ knot Floer ranks in \w{knot\_floer\_homology}~1.2.3~\cite{HFK} supporting the geometric hypotheses of Theorem~\ref{thm:knot-covers}.
\end{enumerate}

\smallskip\noindent\emph{Scope of the formal checks.}
For $W$ the archived Lean~4.37.1 results in \w{W6.Scene} concern
the given words. Theorems \w{marking}, \w{kernelUnique},
\w{invariant} and \w{meridianRank} give the split model, uniqueness
for equivariant $F_8\twoheadrightarrow F_4$ killing $\ell$, the
corresponding normal-subgroup result and rank three for the mark.

A separate local Lean~4.37.1 comparison covers seven targets in
\w{W6.Closed} for $\Gamma_\ell$ of~\eqref{eq:w-long}.
\w{descent} constructs $A_\ell$ and $q_\ell$.
\w{rigidity} proves equality of kernels for equivariant surjections
to $F_4$ even with an endomorphism, using the page theorem.
\w{printed} uses an automorphism and both abelian equalities.
\w{normalized} gives the unique basis change with trivial abelian
action. \w{transport} assumes an identification respecting both
maps of Section~\ref{subsec:k-page}. \w{marked} prescribes the
isomorphism at every height. \w{Surface.coordinates} gives
simultaneous word coordinates for the based surface relation and
the projection. These results do not supply the geometric
identification, a physical meridian or a handlebody. They verify
neither the return argument above nor its rank-five case.

For $M$ the Lean~4.34.1 theorem
\w{allDisk\_\allowbreak dihedral\_\allowbreak cocycle\_\allowbreak rankBound}
in \w{Frontier.\allowbreak SliceAndBraid.\allowbreak Proofs},
also checked in a repaired 4.37.1 port, gives an abstract inequality
$h+2d+b\le kd+a$. Here the representation has dimension $2d$ and
no invariants, $a$ is the dimension of the auxiliary space and $b$
the dimension of the kernel of square evaluation there. Invert
negative generators and conjugate the whole generating tuple by the
inverse of the first conjugator. The first conjugator is then trivial.
For $\mu=x_0$ a transposition acts on $V$, so $\rho(\mu^2)=1$ and
both $\dim\ker(1+\rho(\mu))$ and $\operatorname{rank}(1-\rho(\mu))$
are one. Restriction to $H^1(Z_M;V)$ followed by square evaluation
agrees with evaluation on every cocycle. Thus $d=1$, $a=b=4$
give $h+2\le k$. The extension, dimensions and duality inequality
$4\le 2h$ come from Section~\ref{sec:m-lower}. No local comparison
verifies the movies, fusion numbers, disk topology, covers or the
paper as a whole.

\appendix
\section{Certificate data}\label{app:certs}
\subsection{Diagram and move records}\label{app:pd}
Rows follow in zero-based order. Each move lists the zero-based crossing indices of its face; singletons denote Type~I moves, pairs Type~II moves, and triples Type~III moves. No new crossing indices are allocated after the last saddle.
\begingroup\fontsize{7.2}{8.7}\selectfont
\par\medskip\noindent\textbf{Diagram $W$}\par\nopagebreak\begin{verbatim}
(1,17,2,16) (35,2,36,3) (3,26,4,27) (27,4,28,5) (5,34,6,35) (6,12,7,11) (12,8,13,7)
(33,8,34,9) (9,32,10,33) (10,14,11,13) (31,14,32,15) (15,30,16,31) (17,1,18,38)
(18,23,19,24) (22,19,23,20) (20,30,21,29) (28,22,29,21) (37,25,38,24) (25,37,26,36)
\end{verbatim}
\par\medskip\noindent\textbf{Moves for $W$}\par\nopagebreak\begin{verbatim}
(14,30) (11,15,29) (0,23,33) (27,28,34) (8,9,10) (3,4,34) (4,26,28) (3,26,27) (21,22,36)
(4,20,22) (19,25,32) (12,23,33) (13,23,24) (23) (6,7,10) (22,28,32) (19,22,34) (6,9,31)
(19,27,32) (27,28,34) (17,24,33) (7,8,31) (8,9,10) (18,24,33) (8,22) (5,9,31) (9) (12,13,17)
(11,16,29) (0,17,29) (13,29) (5,7,10) (1,33,35) (26,31,32) (3,19,31) (20,31) (7,26,28)
(2,4,36) (10,28,32) (15,28) (6,11,25) (1,21,33) (10,16,32) (1,2,4) (2,21,35) (2) (4,33,35)
(7,16,26) (5,7,10) (7,25) (5,26,32) (1,21,33) (3,19,35) (5,35) (24,33,36) (3,17,26)
(4,18,26) (0,3,6) (1,26,36) (18,36) (21,24,26) (26) (17,19,32) (24,32) (16,17,34) (16,21,33)
(1,16) (4,12,21) (6,21) (19,33,34) (10,33) (0,11,34) (0,19) (11,12) (3,27,34) (3,17) (34)
(4,27)
\end{verbatim}
\par\medskip\noindent\textbf{Diagram $M$}\par\nopagebreak\begin{verbatim}
(34,0,35,165) (35,146,36,147) (147,164,148,165) (118,164,119,163) (162,120,163,119)
(161,37,162,36) (160,145,161,146) (104,37,105,38) (103,120,104,121) (105,145,106,144)
(143,107,144,106) (38,107,39,108) (55,108,56,109) (121,55,122,54) (53,103,54,102)
(122,109,123,110) (110,101,111,102) (76,33,77,34) (75,149,76,148) (74,117,75,118)
(52,74,53,73) (116,51,117,52) (149,51,150,50) (123,87,124,86) (85,101,86,100) (56,88,57,87)
(39,89,40,88) (142,89,143,90) (90,160,91,159) (141,158,142,159) (84,111,85,112)
(83,73,84,72) (115,82,116,83) (114,71,115,72) (150,82,151,81) (151,71,152,70) (80,50,81,49)
(32,79,33,80) (113,19,114,18) (17,113,18,112) (16,99,17,100) (152,19,153,20) (153,99,154,98)
(124,15,125,16) (57,14,58,15) (125,155,126,154) (97,20,98,21) (40,13,41,14) (41,59,42,58)
(42,156,43,155) (59,157,60,156) (12,157,13,158) (96,70,97,69) (21,68,22,69) (95,49,96,48)
(31,94,32,95) (11,60,12,61) (30,47,31,48) (29,23,30,22) (140,61,141,62) (28,67,29,68)
(66,23,67,24) (139,11,140,10) (65,47,66,46) (9,139,10,138) (62,137,63,138) (91,136,92,137)
(8,43,9,44) (7,126,8,127) (6,28,7,27) (24,6,25,5) (26,128,27,127) (128,26,129,25)
(129,4,130,5) (44,3,45,4) (130,45,131,46) (63,2,64,3) (64,132,65,131) (92,1,93,2)
(93,133,94,132) (133,78,134,79) (77,134,78,135) (135,1,136,0)
\end{verbatim}
\par\medskip\noindent\textbf{Moves for $M$}\par\nopagebreak\begin{verbatim}
(13) (10,27) (11,26) (12,25) (15,23) (16,24) (30) (40,42) (43,45) (48,49,50) (44,50) (47,49)
(51) (9,28,29) (66,78,82) (1,5,6) (22,34,36) (21,32,36) (65,76,82) (56,59,62) (7,8,48)
(73,74,75) (9,28,62) (29,62) (1,5,6) (6,9,28) (38,39,41) (41) (65,76,82) (6,56,59) (6,64)
(46,52,53) (4,5,48) (58,60,61) (68,69,71) (4,8,28) (4,56) (8,9,59) (33,35,39) (68,69,72)
(67,68,75) (66,78,82) (1,48,59) (73,76,77) (66,78,82) (46,52,61) (2,3,59) (31,35,38) (31,33)
(35,53) (0,3,48) (54,55,57) (73,76,77) (3,8,78) (21,22,39) (22,36,38) (21,36) (3,8,78)
(54,55,57) (0,1,2) (65,76,82) (8,76,78) (3,76) (46,52,61) (67,68,75) (8,65,66) (5,7,28)
(5,67) (9,78,82) (2,82) (9,66) (14,20,52) (0,7,28) (28,78) (54,55,57) (1,48,65) (68,69,72)
(0,73,75) (0,74) (63,75,77) (7,8,63) (54,75,79) (7,54) (70,72,73) (58,60,61) (20,60,71)
(70,72,73) (68,69,72) (20,60,72) (8,77,79) (1,48,65) (8,77,79) (32,34,39) (8,77,79)
(1,63,65) (32,34,39) (18,19,59) (32,34,39) (39,59) (20,60,72) (17,19,48) (46,55,58)
(17,19,48) (68,69,72) (8,77,79) (14,55,71) (69,72,73) (32,34,38) (32) (14,55,71) (22,57,58)
(14,55,71) (57,71) (18,19,38) (34,37,58) (1,63,65) (1,38,48) (38,65) (69,72,73) (52,55,60)
(19,37,60) (18,58,60) (68,69,72) (18,19,34) (68,69,72) (70,72,73) (18,19,34) (1,17,81)
(8,77,79) (18,19,34) (63,75,77) (1,60,81) (1,58) (8,46,61) (19,34,81) (18,81) (34,80)
(63,75,77) (22,75) (61,77) (46,79) (72) (70,73) (68,69) (14,20,52) (8,52) (14,55) (19,20,37)
(20,60) (19,37,63) (17,63) (19) (37,48)
\end{verbatim}
\par\medskip\noindent\textbf{Surgery diagram before filling}\par\nopagebreak\begin{verbatim}
(31,60,32,61) (63,30,60,31) (52,61,53,62) (62,51,63,52) (36,54,37,53) (54,38,55,37)
(25,50,26,51) (49,24,50,25) (41,32,42,33) (14,33,15,34) (13,41,14,40) (34,39,35,40)
(35,12,36,13) (38,12,39,11) (26,24,27,23) (27,5,28,4) (22,3,23,4) (21,29,22,28) (2,30,3,29)
(1,20,2,21) (10,55,11,56) (56,9,57,10) (8,57,9,58) (58,7,59,8) (6,59,7,48) (48,5,49,6)
(15,42,16,43) (43,16,44,17) (17,44,18,45) (45,18,46,19) (19,46,0,47) (47,0,20,1)
\end{verbatim}
\par\medskip\noindent\textbf{Diagram $L$}\par\nopagebreak\begin{verbatim}
(47,0,48,1) (84,43,85,44) (105,49,106,48) (126,46,127,45) (53,88,54,89) (81,70,82,71)
(106,2,107,1) (120,6,121,5) (83,129,84,128) (119,100,120,101) (104,125,105,126)
(61,103,62,102) (59,123,60,122) (62,51,63,52) (63,86,64,87) (60,3,61,4) (72,57,73,58)
(85,54,86,55) (44,55,45,56) (127,57,128,56) (107,59,108,58) (4,67,5,68) (87,64,88,65)
(52,65,53,66) (121,69,122,68) (101,67,102,66) (93,38,94,39) (69,80,70,81) (73,46,0,47)
(2,124,3,123) (76,98,77,97) (129,12,130,13) (117,41,118,40) (114,28,115,27) (130,37,131,38)
(29,19,30,18) (74,25,75,26) (116,18,117,17) (90,15,91,16) (20,99,21,100) (31,96,32,97)
(11,37,12,36) (9,111,10,110) (8,24,9,23) (50,104,51,103) (49,125,50,124) (34,112,35,111)
(33,25,34,24) (35,11,36,10) (14,91,15,92) (19,31,20,30) (22,8,23,7) (95,28,96,29)
(92,13,93,14) (6,79,7,80) (98,78,99,77) (21,78,22,79) (32,75,33,76) (42,89,43,90)
(39,17,40,16) (41,119,42,118) (26,114,27,113) (94,115,95,116) (131,112,74,113)
(82,110,83,109) (71,109,72,108)
\end{verbatim}
\endgroup
\subsection{\texorpdfstring{The page of $W$ and the free quotient on $L$}{The page of W and the free quotient on L}}\label{app:words}
A dot denotes the empty word. Read each list in sequence across lines. For $L$, the $66$ words are listed in order of \emph{outgoing} underpass from row $0$ to row $65$.
\begingroup\fontsize{7.2}{8.7}\selectfont
\par\medskip\noindent\textbf{$H$}\par\nopagebreak\begin{verbatim}
adgeacAbGFDCadgeacdfgBaCAEGDA adgeacAbGFDCAEGFhCHfgf adgeacAbGFhcHffgBaCAEGDA
adgeacAbGFFhCHfgBaCAEGDAcdfgBaCAEGDA FeacdfgBaCAEGDA FeaadFhCHfgBaCAEGDAcdfgBaCAEGDA
adgeacAbGFDCadgeacAbGFhcHfDAAEfadgeaHfgf fgBaCAEGDA
\end{verbatim}
\par\medskip\noindent\textbf{$J$}\par\nopagebreak\begin{verbatim}
cdEfDADCfgBEGFcdaDC cdEfDAFeabhdFeaEBAEfDCH cdADCfgBEGFcdaDC cdADCfgebGFcdaH
hcdFeabeAEfDHeADCfgebGFcdadFeDC hcdFeabeAEfDH hdFeaEhdFeaEBAEfDCH hcdFeabGFcdaDC
\end{verbatim}
\par\medskip\noindent\textbf{$Y$}\par\nopagebreak\begin{verbatim}
cdADChadgea . fgBAEfDCAEGDA cdadFhADCfgBaCAEGDA cdaHfDCAEGDA
cdaHfDAbGFcdaHfDHfgeaadgeacAAEfDCAEGDA cdadFeaaCAEGDA cdaHfgeaadgeacAAEfDCAEGDA cdadgea
cdADChadgeacdadgea cda cdEGDADCAEGDA cdADCh hAEGDA cdaHfDADCAEGDA cdaHfgea
cdaHfDHfgeaadgeacAAEfDCAEGDA fgBaCAEGDA h
\end{verbatim}
\par\medskip\noindent\textbf{$V$}\par\nopagebreak\begin{verbatim}
ChDc ChDaEbGhCeChDaEbAbFcH EfBdHcBeAc CaEbChDbFedHc hCfBaBeAdHdHc hCfBaEbChDbFedHc
ChDEfBdHcBeAbFeChDaEbAbFcH h
\end{verbatim}
\par\medskip\noindent\textbf{$T$}\par\nopagebreak\begin{verbatim}
D . . c . . cDCBaBccD Bc
\end{verbatim}
\par\medskip\noindent\textbf{Free labels on $L$}\par\nopagebreak\begin{verbatim}
yyyxyXXXyyyXYYYxyXYXyyyyxYYYxxxYXYxyXXyyyXYYYYxyxYXyyyxYYYxxxYXYYY
yxyxYXYYxyXYxxxYYYxYXyyxyXYXY
yyyxyXXXyyyXYYYxyXYXyyyyxYYYxxxYXYxyXXyyyXYYYYxxxxYYYxxYXyxyXXXyyyXYYYYxyxYXyyyxYYYxxxYXYYY
yyxyxYYYYxxYXYY yxyxYXYY yxyXyyyXXXXyxyXYxxxYYYxYXYxxxxYYYxYXY yyxyXXyyyXYYYYxxxxYYYxxYXYY
yxyXYXyyyxYYYxxxYXYYYxyxYXY yxyxxYXYYYxyXYxxxYYYxYXyyyxyXXYXY
yxyXXYXyyyyxYYYxxxYXYYYYxyxxYXY yyyxyXXXyyyXYYYxyXYxxYYYYxyxYXyyyxYYYxxxYXYYY
xyXYxxxYYYxxxYXYYxyxYXyxyXXXyyyXXXyxYX yyyxYYYxxxYXYYxyxYXyxyXXXyyyXYYY
xyXYxxxYYYxxYXYxyXyyyXXXyxYX xyxYXY xyXYXyyyyxYYYxxxYXYYxyxYXyxyXXXyyyXYYYYxyxYX
yyxyXXyyyXYYYYxyxYXyyyxYYYxxYXYY xyXYxxxYYYxYX yyxyxYXYYY yxyxxYYYYxYXY
yxyXyyyXYYYYxxxxYYYxYXY yxyXYXYxyxxYXY yxyXXYxxxYYYxxYXY yxyXXYxxxYYYxxxYXYxyXXyyyXXXyxxYXY
yyyxYYYxxxYXYYY xyXYxxYYYYxyxYX yxyXyXYxyxyXYYYYxyXYxxYYYYxyxYXyyyyxYXYXyxYxYXY
yxyXyyyXXXyxYXYxxxxYYYxYXY yyyxyXXXyyyXYYYYxyxYXyyyxYYYxxxYXYYY YxyxYX yxyXYxxxYYYxYXY
yxyXyXYxxYYYxyXYXyyyyXXyxYxxxYYYXYxxYYYYxyxYXyyyXXyxYxYXY yxyXXYxxxYYYxxxYXXXyxxYXY
yxyXyXYxyxyXYYYYxxxxYXYXyxYxYXY
yxyXyXYxyxyXYYYYxyXYXyyyyXXyxYxxxYYYXYxxYYYYxyxYXyyyyxYXYXyxYxYXY yxyXXYxxyxYXYXyxxYXY
yxyXyyyXXXyXYXyyyyXXyxYxxxYYYXYxxYYYYxyxYxxxYYYxYXY yxyXXYxxyxyXYYYYxxxxYXYXXyxxYXY
yxyXyXYxxYYYYxyxYxYXY yxyXXYXyyyyyxYYXYxyxyXYYYYYxyxxYXY
yxyXyyyXXXyXYXyyyyXXyxYxxxYYYXYxxyxYXYXyxyyyXXXyXYxxYYYYxyxYxxxYYYxYXY
yxyXyXYxxYYYYxyxYXyyyXXyxYxYXY yxyXyXYxyxyXYYYYYxyxYXyyyyxYXYXyxYxYXY
yxyXyyyXXXXyyyyxYYXYxyxyXYYYYYxyxYXyyyyxYXYXyxyyXYYYYxxxxYYYxYXY
xyXYxxxYYYxxxYXYxyXXyyyXXXyxYX xyXYXyyyyxYYYxxxYXYxyXXyyyXYYYYxyxYX
yxyXyXYxyxyXYYYYxyXYXyyyyyxYXYxYYYYxyxYXyyyyxYXYXyxYxYXY
yxyXyyyXXXXyyyyxYYXYxyxyXYYYYxyXYXyyyyyxYXYxYYYYxyxYXyyyyxYXYXyxyyXYYYYxxxxYYYxYXY
yxyXyXYxxyxYXYXyxYxYXY yxyXXYxyxYxYXY yxyXXYxxyxYYXYxyxyXYXXyxxYXY
yxyXyyyXXXXyyyyxYYXYxyxyXYYYYxxxxYYYxYXY yxyXyyyXXXyXYxxYYYYxyxYxxxYYYxYXY
yxyXyXYxxYYYxyXYxxYYYYxyxYXyyyXXyxYxYXY yxyXyyyXXXXYxyxYxxxYYYxYXY yxyXXYxxYYYYxyxxYXY
yxyXyyyXXXyXYXyyyyyxYYXYxyxyXYYYYYxyxYxxxYYYxYXY yxyXyyyXXXyXYXyyyyyxYXYxYYYYxyxYxxxYYYxYXY
yxyxxYXYxyXYXY yxyXXYxxxyxYXYXXyxxYXY yxyXXYxxxYYYxxxxYXYxyXXXyyyXXXyxxYXY yxyXyXYxyxYYxYXY
yxyXyXYxyxyXXXyXYxxYYYYxyxYxxxYXYXyxYxYXY
yxyXyyyXXXXyyyyxYYXYxyxyXYYYYxyXYXyyyyXXyxYxxxYYYXYxxYYYYxyxYXyyyyxYXYXyxyyXYYYYxxxxYYYxYXY
yxyXyyyXYYYxyXYxxxYYYxYXyyyxYYYxYXY yxyXyyyXYYYYxyxYXyyyxYYYxYXY
\end{verbatim}
\endgroup
\subsection{Integer certificates for the cyclic covers}\label{app:price}
Read each $\mathrm{F}k$ table ($0\le k\le 8$) as slot weights followed on a new line by end costs $A(i,j)$ in signed lexicographic pair order $i<j$ on matching darts. Only the area table groups paired end costs by emitted letter $(X,Y,x,y)$ in ascending order of $|i|<|j|$, two decimal digits per cost; ignore line breaks within its digit strings.
\begingroup\fontsize{7.2}{8.7}\selectfont
\par\medskip\noindent\textbf{Area, $D=100$, slot weights then paired end costs by letter}\par\nopagebreak\begin{verbatim}
1 1 1 3 2 1 11 15 11 7 17 13 9 7 2 0 25 5 14 0 7
\end{verbatim}
\begin{verbatim}
X 4135322834384934444446355039432546353428515147403944473145216020373823344354306045435323
  5045543749424020464839
Y 4547464746443524495240445230394936575646552045483032373234472042404349474146554043224039
  54
x 4054463637513857203829393234364433423843293234423844273129432744383936333729372325263259
  3532284533433945452041
y 4630383931453341423837413743283338273032334026343638342835314538243133372720312134462024
  24
\end{verbatim}
\par\medskip\noindent\textbf{F0, $D=112$}\par\nopagebreak\begin{verbatim}
8 -8 31 -8 9 0 18 0 0 0 32 9 23 0 -2 33 0 23 -18 23 -5
54 52 49 43 67 56 43 57 59 44 41 20 48 16 16 12 44 8 20 50 52 44 61 48 29 69 62 11 32 19 13
11 19 11 11 15 12 27 56 61 51 10 48 43 66 36 18 10 16 11 18 28 34 32 17 26 50 18 88 42 42 35
8 56 56 38 43 54 30 61 29 21 30 38 31 35 23 56 20 51 36 29 28 25 44 36 36 69 38 13 24 29 40
19 46 46 64 50 52 81 63 74 46 60 64 64 71 61 64 64 51 55 48 35 43 49 8 21 45 26 51 37 38 24
22 36 42 50 35 27 41 33 63 56 39 47 51 13 11 26 8 13 34 56 56 34 64 52 16 30 24 18 27 25 54
38 50 14 81 43 74 28 36 44 27 19 88 41 43 23 33 48 46 24 62 46 24 56 33 23 66 48 56 51 56 56
46 56 56 18 27 37 35 39 22 59 39 40 25 81
\end{verbatim}
\par\medskip\noindent\textbf{F1, $D=28$}\par\nopagebreak\begin{verbatim}
5 -2 -2 5 -1 5 0 10 -2 8 -2 2 0 8 -6 2 4 0 8 -2 2
2 12 15 3 8 18 16 10 9 8 8 10 10 12 14 6 13 2 8 5 8 3 8 11 2 10 2 15 12 21 7 9 16 18 2 18 15
6 14 15 6 2 11 7 14 6 9 11 11 6 6 22 13 8 12 15 15 10 24 12 10 18 16 2 10 8 11 6 2 2 8 10 12
12 14 9 8 8 11 10 12 12 14 2 8 15 11 24 14 16 4 10 24 6 12 4 2 12 7 3 10 2 10 20 15 4 11 10
11 6 2 2 8 16 11 3 10 6 12 16 12 12 18 17 12 12 21 19 14 18 11 6 11 14 12 13 12 13 12 12 8
14 2 14 17 8 16 8 5 6 7 6 14 11 7 14 10 2 7 7 13 7 16 7 9 13 10 2 6 2 8 2 5 3 4 3 16 14 2 13
10 8 2 8 11 12 11 10 2 16 18 22 16 20 18 10 9 14 11 16
\end{verbatim}
\par\medskip\noindent\textbf{F2, $D=28$}\par\nopagebreak\begin{verbatim}
-2 1 6 1 5 -1 -2 9 -9 11 5 -4 2 2 4 2 1 2 -1 8 2
9 2 9 16 6 15 6 6 9 9 11 7 9 5 7 6 3 2 5 12 12 19 16 18 9 16 12 13 10 6 12 13 10 19 10 6 6 9
14 18 2 2 7 14 16 9 6 2 8 2 6 15 13 2 2 6 19 6 24 12 10 6 6 9 20 11 11 9 9 11 18 17 13 15 11
13 12 2 8 11 8 10 13 8 21 11 17 20 6 2 11 10 7 6 2 11 2 9 14 14 9 9 6 20 18 18 13 20 4 2 2 4
11 11 6 12 2 8 11 2 9 4 11 8 2 6 8 6 2 2 5 12 2 11 2 9 5 2 15 5 11 7 12 16 18 2 9 12 8 12 14
19 8 8 17 7 13 2 7 2 9 6 15 13 2 2 16 9 6 12 15 16 18 9 16 12 12 24 6 6 15 6 6 16 8 15 18 6
2 12 8 8 6 13 2 9 2 5 11 11
\end{verbatim}
\par\medskip\noindent\textbf{F3, $D=84$}\par\nopagebreak\begin{verbatim}
0 0 22 6 8 -15 15 0 6 16 26 0 0 0 0 8 6 0 21 15 -8
36 36 36 29 28 22 36 50 29 20 6 6 6 14 6 15 6 6 6 36 36 15 35 22 29 29 22 42 50 36 34 50 35
36 35 28 42 15 42 29 36 56 35 28 28 36 35 21 40 42 6 42 48 13 27 36 27 36 28 36 35 63 28 36
22 28 36 36 57 36 8 28 29 36 36 29 42 22 36 22 22 6 36 21 36 14 7 28 34 19 20 33 47 33 21 36
42 35 42 28 42 49 28 34 6 34 28 6 36 6 20 34 28 36 43 35 63 42 14 50 21 13 6 13 22 36 15 20
20 14 13 22 20 6 20 29 22 42 14 28 34 21 6 22 48 20 6 42 42 48 41 34 6 49 6 27 36 56 49 42
28 50 28 27 29 20 20 41 36 6 42 56 42 28 36 14 16 28 28 28 8 6 13 34 22 15 22 41 34 20 63 34
27 56 13 49 20 27 27 35
\end{verbatim}
\par\medskip\noindent\textbf{F4, $D=182$}\par\nopagebreak\begin{verbatim}
0 0 31 9 20 -11 -9 58 0 33 0 0 0 40 11 38 2 11 0 40 0
91 71 91 91 71 109 89 71 78 91 91 51 91 71 71 71 80 20 80 71 71 82 71 80 78 91 78 64 80 60
60 71 60 91 40 51 51 51 82 64 62 22 71 51 82 40 33 13 53 33 42 104 64 33 33 29 91 40 140 80
71 31 20 31 84 64 73 51 51 51 51 111 91 91 80 111 60 60 40 80 91 91 80 60 91 80 71 131 91 40
71 60 91 40 60 13 33 42 31 71 51 60 33 75 64 64 53 73 73 62 44 51 53 80 91 60 40 40 60 22 73
42 62 49 20 38 91 51 31 31 51 71 31 78 58 31 58 40 60 40 29 40 71 51 60 58 71 58 60 69 80 91
51 69 91 71 71 20 51 31 40 49 111 71 40 31 102 40 60 20 60 62 71 78 80 78 91 100 29 58 78 58
20 58 58 58 67 78 65 71 91 91 20 51 20 38 13 49 40 91
\end{verbatim}
\par\medskip\noindent\textbf{F5, $D=2772$}\par\nopagebreak\begin{verbatim}
719 -376 413 268 418 -182 0 1050 -836 1046 0 0 0 198 306 0 908 91 -306 413 -98
1855 1307 2023 1792 1036 1743 564 1260 1176 847 1141 910 847 434 497 611 198 245 1153 1160
1260 1155 994 1554 809 1260 539 814 954 198 270 450 198 198 541 471 282 917 611 1545 366 198
917 331 1512 268 1470 679 835 847 1036 1701 1197 1260 847 756 1549 525 2268 1855 1288 1057
693 1132 2150 1090 1657 1438 1244 1620 1293 1197 1260 1260 896 987 681 422 315 1223 574 1197
1078 504 1031 681 336 2140 1260 847 469 1094 611 399 1132 864 252 1260 1188 1260 1223 1260
633 1977 2178 1879 1926 1963 735 936 616 957 784 847 1085 716 198 350 1223 1188 1260 1223
1260 219 231 420 1260 581 644 231 1328 1097 670 1461 198 1062 481 434 695 198 413 1153 1323
1162 1638 396 1260 707 198 198 219 723 653 303 919 198 224 306 1223 1116 1223 399 1512 350
847 434 1384 1260 424 198 1057 931 1617 648 1099 707 483 1442 434 483 1484 424 434 315 753
1260 1001 396 207 1029 1260 1099 812 518 847 315 198 959 663 1321
\end{verbatim}
\par\medskip\noindent\textbf{F6, $D=1120$}\par\nopagebreak\begin{verbatim}
-221 428 49 104 39 141 -141 80 -80 0 500 -252 344 48 221 252 -141 221 0 -52 140
476 357 321 469 504 647 420 452 462 468 630 308 402 370 469 493 640 287 363 305 150 305 501
497 270 512 382 273 266 490 480 505 292 270 427 196 490 463 949 725 463 80 452 404 774 197
150 80 378 270 498 259 549 87 178 143 588 235 960 91 556 213 80 560 679 452 419 287 456 560
249 528 80 342 261 528 608 342 402 254 340 602 423 655 735 364 571 703 140 80 137 217 308
109 129 549 315 499 206 802 640 560 287 310 430 620 535 413 146 182 393 287 186 139 539 458
80 140 419 80 395 499 153 497 508 640 364 598 80 640 150 305 298 441 214 218 354 227 286 370
80 156 150 346 342 80 357 290 610 663 508 686 469 497 735 469 564 80 354 80 126 730 491 753
235 508 627 190 493 427 279 438 441 417 512 480 558 911 337 640 588 361 323 431 294 473 560
512 312 252 196 364 220 598 80 505 287 251 80 385
\end{verbatim}
\par\medskip\noindent\textbf{F7, $D=462$}\par\nopagebreak\begin{verbatim}
154 -84 89 -9 158 -56 135 61 -70 0 196 -72 72 0 42
112 70 70 98 105 203 96 259 189 126 294 329 96 198 91 187 254 175 80 196 100 105 172 135 140
100 33 135 70 33 63 294 126 196 217 187 33 280 287 145 126 126 33 182 33 71 187 224 222 56
56 84 70 147 40 298 282 193 396 284 158 170 33 149 217 359 294 126 217 49 56 42 70 33 94 98
257 56 42 154 47 80 317 280 133 224 70 105 68 247 135 135 198 175 126 140 103 131
\end{verbatim}
\par\medskip\noindent\textbf{F8, $D=9198$}\par\nopagebreak\begin{verbatim}
0 1114 2505 -316 2619 1646 0 1212 1727 -1527 1787 1197 412 0 0
3690 4061 2661 4390 3604 2745 3942 4944 2416 2652 3619 4151 4151 3948 3402 657 1625 2604 657
1519 2057 3030 1309 657 3519 657 2484 4249 1854 2973 3597 2571 2940 4271 3641 4292 657 1253
756 1792 1489 992 2546 3164 657 2189 4808 657 3506 3634 1016 3137 1819 1863 1317 3592 4362
4265 5995 6749 4348 1302 657 2303 4808 5880 5601 5970 3933 2605 3942 1581 2297 4390 2945
1189 4808 2108 657 2633 2087 2189 4851 4572 4808 3933 1084 3116 4922 3488 4480 4235 4054
5027 5781 657 3597 2542
\end{verbatim}
\endgroup

\subsection{The page calculation for the smoothing}\label{app:kpage}
Use the alphabet $a,\ldots,j$ on the open page. Each of the first
three rows below is a list of ten words (continued across lines) giving
the values on these letters in order. The target of $T$ has its own
alphabet $a,\ldots,e$. A dot denotes the empty word. The last eight
entries give $Y_i$ by original row number. Concatenate the three
lines of the last word. The propagation rule and checks are in
Section~\ref{subsec:k-page}.

\begingroup\small
\begin{verbatim}
H
FDjIdbaDhjIHCieGcAfBEgDhjIHJd FDjIdbaDhjIHCieGcAfBEgDhiJdf
DjdGebFaCdbFDjeGcAfBEgDJd DjdGebFaCdbFaJd DjdGebFaCiJdf
FDjIdbaDhjIHCieGcAfBEgDhdf DjdGebFaCdb DjdGebFaCdEJdfBDcAfBEgDJd
DjdGebFaCdbFDjeDJd DjdGebFaCdbF
J
GebFaCgEIchiJHdAbFaIHeBfGj JgFbEg
JgFbEhiAfBaDhjIHCieGcAfBEgJdIHIchiJHjGebFaCgEIchiJHdAbFaIHeBfGj
JgFbEhiAfBaDhjIHCieGcAfBEgJdIHeBfGj
JgFbEhiAfBaDhjIHCieGcAfBEgJdJHeBfGj Jg
JgFbEhiAfBaDhjIHCieGcAfBEgJdIHCHeBfGj
JgFbEhiAfBaDhjIHCieGcAfBEgJdAfEhiDjGebFaCgEIchiJHdAbFaIHeBfGj
JgFbEhiAfBaDhjIHCieGcAfBEgJdIHeGjDjGebFaCgEIchiJHdAbFaIHeBfGj
JgFbEhiAfBaDhjIHCieGcAfBEgJdIHeBfGjDjGebFaCgEIchiJHdAbFaIHeBfGj
T
bAbCbCB aB bcBcdCdCdEcDCbCB bcBcdCdCB bcBcdCB . bcBcdCdCdECB
bcBcdCdCbeDcDcDCbCB bcBcdCdCdECbCB bcBcdCdCdECB
Seeds
 4 JgFbEhiJHdGebFaCgEIchiJHdABDiJdfDjADjdGebFaCd
14 .
17 JgF
25 JgFaDhjIHCieFaJHeBfGjGeBfJgFbEhceBfGjDjGebFaCgEIchiJHdAbFaIchiJd
29 JgFbFaJHeBfGjGeBfJgFbEhceBfGjDjGebFaCgEIchiJHdAbFaIchiJd
49 Ge
61 JgFbEdADjAfB
32 DebFaJdaGebFaCgEIchiJHdABDHdGebFaCgEIchiJHdABDiJdfDjADjeDJdaJdFD
   jIdbaDhjIHCieGcAfBEgDhdfDjADjhiJHdGebFaCgEIchiJHdABDiJdfDjADj
   dGebFaCdbFaJd
\end{verbatim}
\endgroup

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}